\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{multirow}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[margin=0.80in]{geometry}
\usepackage{hyperref}
\usepackage[numbers,sort&compress]{natbib}

\newcommand{\code}[1]{\texttt{\nolinkurl{#1}}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{proposition}{Proposition}

\newtheorem{remark}{Remark}

\title{Fewer Gates, Worse Circuit: Coherent Phase Accumulation, Signed-Dwell Susceptibility, and Protected Compilation on a Superconducting Processor}

\author{Robert Kadlec\thanks{ORCID: 0009-0003-9245-8130; \texttt{kadlecr@mail.muni.cz}}\\
\small Masaryk University, Brno, Czech Republic}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Two-qubit (2Q) gate minimization is a central heuristic in noisy quantum compilation, yet minimizing entangling gates without accounting for coherent phase-accumulation symmetry can invert compilation rankings: a shallower, gate-minimal circuit can drop to near-random performance while a 50\% deeper \texttt{SWAP}-routed equivalent outperforms it. Using moving-frame operator sensitivity, we derive the exact leading, second-order pure-state coherent loss $L_{\mathrm{coh}}(C)$ from the first-order moving-frame generator---retaining inter-window covariances and discrete gate phase offsets---and extract a tractable diagonal \emph{signed-dwell} heuristic capturing how un-echoed $Z$-commuting windows amplify both static frequency detuning ($\Delta f_q$) and quasi-static dephasing ($1/T_{2,q}^*$) quadratically in dwell duration. Within an explicit global-depolarizing reference model of three-qubit Grover search, we prove closed-form success probabilities $F_1(\phi)$ and $F_2(\phi)$, the exact crossover threshold $\phi_{\mathrm{crit}} = \arccos\!\bigl[(-3+\sqrt{7+42(1-\varepsilon)^{\Delta N}})/4\bigr]$ (asymptotically $\sqrt{\frac{3}{2}\Delta N\,\varepsilon}$) at which an un-echoed minimal circuit loses to a deeper zero-phase \texttt{SWAP} compilation, and a zero-2Q-overhead active-block midpoint $X$-echo construction for the 8-\texttt{CZ} linear-chain \texttt{CCZ} via exact Clifford conjugation, alongside the general Boolean phase-oracle derivative $X_a U_f X_a = U_{D_a f} U_f$ (which incurs $U_{D_a f}$ in general). Across 86 live hardware jobs ($704{,}512$ raw shots) plus 13 emulator verification jobs on the 9-qubit superconducting processor QuTech Delft Tuna-9---comprising five exploratory baseline runs, two locally SHA-256 hash-locked pre-specified diagnostic/validation plans, and an exploratory chip-wide survey---we diagnose a reproducible compilation inversion in 16-\texttt{CZ} minimal Grover search ($11.72\%$--$14.29\%$ raw vs.\ $18.04\%$--$23.72\%$ for 24-\texttt{CZ} \texttt{SWAP}). Direct phase tomography (average slope $-112.0^\circ$/\texttt{CCZ} with step dispersion $-105.6^\circ$ to $-123.1^\circ$), multi-delay Ramsey spectroscopy at coprime $20\,\mathrm{ns}$ multiples ($\Delta f_{q_1} = -764$ to $-791\,\mathrm{kHz}$), direct 12-\texttt{CZ} \texttt{SWAP}-\texttt{CCZ} tomography ($-92.1^\circ$), conditional $ZZ$ controls ($+3.5^\circ$), and a single-quadrature 32-gate $R_z$ phase probe (compatible with principal Branch~A $\approx 4.1$--$4.3\,\mathrm{ns}$ or mirror Branch~B $\approx 14.4$--$14.7\,\mathrm{ns}$ Ramsey-equivalent overhead per submitted instruction, plus periodic aliases, excluding simple $0$ and $20\,\mathrm{ns/gate}$ free-evolution hypotheses) isolate persistent rotating-frame detuning on qubit $q[1]$ (microscopic origin not established from cloud access) as the primary driver while disfavoring the tested $ZZ$, logical-compilation, and readout-drift hypotheses. Causal interventions lift 16-\texttt{CZ} Grover targeting $\ket{000}$ from $11.72\%$ to $46.20\%$ raw ($46.24\%$ readout-mitigated; $+34.48\,\mathrm{pp}$ vs.\ bare, $+26.25\,\mathrm{pp}$ vs.\ 24-\texttt{CZ} \texttt{SWAP}) via prospective $R_z(+110^\circ)$ compensation---while opposite-sign $R_z(-110^\circ)$ drops it to $6.07\%$---$41.66\%$--$42.65\%$ via active-block midpoint $X$-echo, and $51.04\%$ via zero-overhead role reassignment $q[1]\leftrightarrow q[6]$. On non-ground target $\ket{111}$, active-block midpoint $X$-echo transfers cleanly ($9.77\% \to 37.62\%$ raw; $41.30\%$ mitigated vs.\ $41.53\%$ on $\ket{000}$), whereas role reassignment drops to $29.68\%$ raw ($32.56\%$ mitigated), exposing target-dependent asymmetry. Phase-mitigated compilation also restores monotonic two-iteration depth scaling (32-\texttt{CZ} $32.50\%$ vs.\ 48-\texttt{CZ} \texttt{SWAP} $19.47\%$), and lifts a second coherent Toffoli compute--kickback--uncompute benchmark from $11.30\%$ bare ($13.35\%$ 25-\texttt{CZ} \texttt{SWAP}) to $47.90\%$--$54.28\%$ raw; independently, a five-point controlled phase sweep on a quiet chain ($q[2]\text{--}q[5]\text{--}q[7]$) reproduces the non-monotonic shape, minimum near $140^\circ$, and $180^\circ$ rebound predicted by $F_1(\phi)$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Minimizing two-qubit (2Q) entangling gate counts and circuit depth is a standard compilation objective on noisy intermediate-scale quantum (NISQ) processors~\citep{Shende2009}, because 2Q gates typically exhibit an order-of-magnitude higher stochastic error than single-qubit gates. Noise-adaptive layout and routing compilers~\citep{Murali2019,Tannu2019,Murali2020} refine pure gate-count minimization by weighting physical qubits and couplings using calibration tables of randomized-benchmarking (RB) gate infidelities, readout assignment errors, crosstalk penalties, and scalar $T_1/T_2$ times. Yet real superconducting processors also suffer from coherent low-frequency $Z$ rotations caused by residual frequency detuning, flux-coupler or bias drift, Stark shifts, and gate-induced phase offsets~\citep{Koch2007,Hutchings2017,Vezvaee2025}. Unlike independent depolarizing noise, coherent $Z$ errors accumulate \emph{linearly in amplitude}---and therefore \emph{quadratically in leading infidelity}---whenever a qubit remains un-echoed in a diagonal basis~\citep{Green2013,Proctor2022}.

Under coherent phase errors, aggressive 2Q-gate minimization can trigger a counterintuitive failure mode that we call \emph{compilation inversion}: eliminating \texttt{SWAP} gates can strip away basis-changing operations that previously fragmented phase accumulation, locking a superposition qubit into a long contiguous $Z$-commuting window. A modest frequency offset $\Delta f$ or finite quasi-static dephasing time $T_2^*$ can then drive the shallower, gate-minimal synthesis down to near-random output while a 50\% deeper \texttt{SWAP}-routed equivalent still outperforms it. Moreover, a two-iteration version of the same minimal circuit can outperform a single iteration by more than a factor of two when coherent phase wraps past $\pi$ toward $2\pi$, creating an illusory ``deeper-is-better'' signature that can confound standard depth-scaling benchmarks~\citep{Proctor2022}.

Existing error-suppression techniques address distinct facets of coherent noise. Dynamical decoupling (DD) inserts echo sequences into idle intervals between active gates, spanning classic sequences~\citep{Viola1999,Pokharel2018,Ezzell2023}, DD-enhanced superconducting Grover search~\citep{Pokharel2023}, adaptive idle scheduling (\texttt{ADAPT}~\citep{Das2021}), variational tuning (\texttt{VAQEM}~\citep{Ravi2022}), IBM pulse-level DD benchmarks~\citep{Niu2022}, graph-based large-scale DD embedding (\texttt{GraphDD}~\citep{Coote2025}), and empirical DD learning~\citep{Tong2025}. Context-aware compiling~\citep{Seif2024} goes further by combining idle-slot DD with compensation of active-gate coherent errors and Pauli/correction propagation across gate boundaries, while recent work on virtual-$Z$ compilation~\citep{Vezvaee2025} demonstrates that symmetric phase-gate scheduling materially impacts both algorithmic fidelity and DD efficacy. Dynamically corrected gates~\citep{Khodjasteh2009} suppress coherent errors at the pulse level, and randomized compiling~\citep{Wallman2016} converts coherent errors into stochastic Pauli channels across randomized circuit ensembles.

In tightly packed linear-chain multi-control syntheses---such as an 8-\texttt{CZ} linear-chain \texttt{CCZ} or Toffoli gadget---a complementary structural lever exists directly at the logical synthesis level. On a three-qubit chain $q_L - q_M - q_R$, leaf qubit $q_L$ participates strictly as a \texttt{CNOT} control throughout the \texttt{CCZ} block (while idling only during the four $\mathrm{CZ}_{MR}$ operations on the opposite edge). Rather than relying solely on idle-slot echo insertion or paying $+8$ \texttt{CZ} gates for \texttt{SWAP} routing, a compiler can (i) break physical role symmetry by mapping the longest $Z$-commuting control leg onto the lowest-detuning qubit, or (ii) embed an exact midpoint $X_L$ echo \emph{through} the active entangler block using Clifford \texttt{CNOT}--Pauli conjugation at zero additional 2Q cost.

We develop this framework analytically and test it across an 86-job live hardware campaign ($704{,}512$ raw shots, plus 13 emulator verification jobs) on the 9-qubit superconducting transmon processor QuTech Delft Tuna-9~\citep{QuTechTuna9Docs,QuTechTuna9Backends} (building on Delft conditional-phase transmon architectures~\citep{Rol2019,Negirneac2021}), comprising five exploratory baseline runs, two locally SHA-256 hash-locked pre-specified plans (Phases~1--2 and Phase~4), and an exploratory chip-wide survey (Phase~3). Our main contributions are:
\begin{enumerate}
    \item \textbf{Exact Second-Order Coherent Loss, Signed-Dwell Heuristic, and Grover Reference Phase Diagram (Section~\ref{sec:theory}):} From first-order moving-frame operator sensitivity $A_q(C)$, we derive the exact leading, second-order pure-state coherent loss $L_{\mathrm{coh}}(C)$ retaining inter-window covariances and discrete gate phase offsets, explain via a concrete counterexample why naive per-window sums omit coherent cross-terms, and state the exact closed-form Grover curves $F_1(\phi)$, $F_2(\phi)$, crossover threshold $\phi_{\mathrm{crit}}$, and finite-$T_2^*$ inversion boundary within an explicit global-depolarizing reference model~\citep{Grover1997}.
    \item \textbf{Zero-2Q-Overhead Active-Block Midpoint Echo (Section~\ref{sec:prop2}):} We give an exact algebraic proof that a midpoint $X_L$ echo embeds through the 8-\texttt{CZ} linear-chain \texttt{CCZ} block with zero additional \texttt{CZ} or non-Clifford gates, canceling modeled static detuning (for matched half-block durations) and symmetric $\mathrm{CZ}_{LM}$ $Z$-offsets, and present the general Boolean-derivative identity $X_a U_f X_a = U_{D_a f} U_f$ clarifying when extra entanglers are required.
    \item \textbf{Multi-Probe Hardware Diagnosis on Live Tuna-9 (Section~\ref{sec:diagnosis}):} Combining $8\times 8$ readout calibration~\citep{Nation2021}, $k=0\text{--}4$ direct phase tomography, multi-delay Ramsey spectroscopy at coprime $20\,\mathrm{ns}$ multiples, direct 12-\texttt{CZ} \texttt{SWAP}-\texttt{CCZ} tomography, conditional $ZZ$ tests, and an explicit end-to-end $R_z$/$S$ sign and timing audit, we isolate persistent rotating-frame detuning on $q[1]$ as the primary mechanism while observing opposing-sign phase contributions and substantially larger local transverse visibility loss in sequences containing \texttt{CZ}$(1,4)$ than in \texttt{noCZ14} probes.
    \item \textbf{Causal Rescues, Scope Checks, and Honest Model Tensions (Section~\ref{sec:rescue}):} We validate large causal rescues ($+20$ to $+43\,\mathrm{pp}$) across target $\ket{000}$, non-ground target $\ket{111}$, two-iteration depth scaling, a controlled five-point phase sweep on a quiet chain, a chip-wide 9-qubit survey, and a second coherent Toffoli interference benchmark, while transparently documenting model residuals, $G_2$ model tension, target-dependent role-swap asymmetry, and an exploratory negative over-compensation result (\texttt{P3\_15}).
\end{enumerate}

\section{Coherent Operator Sensitivity, Reference Boundaries, and Active-Block Echoes}\label{sec:theory}

\subsection{Moving-Frame Operator Sensitivity, Exact Coherent Loss, and Signed-Dwell Heuristic}\label{sec:cost}

Consider an $n$-qubit compiled circuit $C$ over duration $T_C$ with ideal partial evolution $U_C(t)$ from $0$ to $t$. Suppose each physical qubit $q$ experiences a quasi-static local phase-error Hamiltonian
\begin{equation}\label{eq:herr}
H_{\mathrm{err}} = \frac{1}{2}\sum_{q=1}^n \delta\omega_q Z_q, \qquad \delta\omega_q = 2\pi\Delta f_q + \eta_q,
\end{equation}
where $\Delta f_q$ is a static (time-window-constant) frequency detuning and $\eta = (\eta_1,\dots,\eta_n)$ is a zero-mean shot-to-shot Gaussian frequency vector with covariance $\Sigma_{qr} = \mathbb{E}[\eta_q \eta_r]$ (with diagonal $\Sigma_{qq} = 2/T_{2,q}^{*2}$ corresponding to a Gaussian Ramsey envelope $\exp[-(t/T_{2,q}^*)^2]$~\citep{Koch2007,Hutchings2017}). We also include discrete deterministic gate-induced single-qubit phase offsets $R_{z,q}(\theta_{g,q}) = \exp(-i\frac{1}{2}\theta_{g,q} Z_q)$ occurring at gate times $t_g$. Transforming to the moving frame of $U_C(t)$, the first-order Magnus error generator is~\citep{Green2013}
\begin{equation}\label{eq:magnus_gen}
K_C = \overline{K}_C + \sum_{q=1}^n \eta_q\, A_q(C), \qquad
A_q(C) \equiv \frac{1}{2}\int_0^{T_C} U_C(t)^\dagger Z_q U_C(t)\, dt,
\end{equation}
where the deterministic generator combines static detuning and discrete gate phase offsets:
\begin{equation}\label{eq:kbar}
\overline{K}_C \equiv \sum_{q=1}^n 2\pi \Delta f_q\, A_q(C) + \frac{1}{2}\sum_{g \in C}\sum_{q=1}^n \theta_{g,q}\, U_C(t_g)^\dagger Z_q U_C(t_g).
\end{equation}
For a pure input state $\ket{\psi_0}$ and general error propagator $U_{\mathrm{err}} = \exp[-i(K_1 + K_2 + \cdots)]$ scaled by small error amplitude $\lambda$ (so $K_1 = K_C = O(\lambda)$ and $K_2 = O(\lambda^2)$), expanding the state infidelity $1 - F = 1 - \mathbb{E}[|\bra{\psi_0} U_{\mathrm{err}}\ket{\psi_0}|^2]$ yields the \emph{exact leading, second-order coherent loss}:
\begin{equation}\label{eq:exact_Lcoh}
1 - F = L_{\mathrm{coh}}(C) + O(\lambda^3), \qquad
L_{\mathrm{coh}}(C) \equiv \mathrm{Var}_{\psi_0}(\overline{K}_C) + \sum_{q,r=1}^n \Sigma_{qr}\, \mathrm{Cov}_{\mathrm{sym},\psi_0}\!\bigl(A_q(C), A_r(C)\bigr),
\end{equation}
where $\mathrm{Cov}_{\mathrm{sym},\psi}(A,B) \equiv \frac{1}{2}\bra{\psi}(AB+BA)\ket{\psi} - \bra{\psi}A\ket{\psi}\bra{\psi}B\ket{\psi}$ and $\mathrm{Var}_{\psi}(A) = \mathrm{Cov}_{\mathrm{sym},\psi}(A,A)$ (under the truncated first-Magnus propagator $e^{-i K_C}$ alone, the remainder is $O(K_C^4)$, whereas for a general propagator $\mathrm{Cov}_{\mathrm{sym}}(K_1, K_2)$ enters at $O(\lambda^3)$).

\paragraph{Why naive per-window sums omit coherent cross-terms.}
Inside any contiguous \emph{diagonal ($Z$-commuting) window} $W = [t_a, t_b]$ in which every intervening gate either commutes with $Z_q$ (idle waits, $R_z, T, T^\dagger, \mathrm{CZ}$, or the control leg of \texttt{CNOT}) or anticommutes with $Z_q$ (ideal instantaneous $X, Y$ echoes), $U_C(t)^\dagger Z_q U_C(t) = y_q(t)\, O_{q,w}$ with $O_{q,w} \equiv U_C(t_a)^\dagger Z_q U_C(t_a)$ and toggling function $y_q(t) \in \{+1,-1\}$. Defining the scalar \emph{signed dwell time} $a_{q,w}$ and net deterministic window phase $\Phi_{q,w}$ (note the factor $1/2$ remains in $A_{q,w} = \frac{1}{2}a_{q,w} O_{q,w}$):
\begin{equation}\label{eq:signed_dwell}
a_{q,w}(C) \equiv \int_W y_q(t)\, dt, \qquad
\Phi_{q,w}(C) \equiv 2\pi\Delta f_q\, a_{q,w}(C) + \sum_{g \in W} y_q(t_g)\,\theta_{g,q},
\end{equation}
the contribution of a \emph{single isolated} window $w$ to Eq.~\eqref{eq:exact_Lcoh} is
\begin{equation}\label{eq:quad_penalty}
L_{\mathrm{coh}}^{(q,w)} = \frac{\kappa_{q,w}}{4}\!\left[\Phi_{q,w}(C)^2 + \frac{2\,a_{q,w}(C)^2}{T_{2,q}^{*2}}\right], \qquad \kappa_{q,w} \equiv \mathrm{Var}_{\psi_0}(O_{q,w}) \in [0,1].
\end{equation}
However, when a circuit contains multiple windows $w$ on the same qubit under quasi-static noise, the same detuning $\delta\omega_q$ acts in every window, so error amplitudes add \emph{before} squaring: $A_q(C) = \frac{1}{2}\sum_w a_{q,w} O_{q,w}$, and cross-window covariances $\mathrm{Cov}_{\mathrm{sym},\psi_0}(O_{q,w}, O_{q,w'})$ can be positive or negative. For example, consider a single qubit initialized in $\ket{+y}$ undergoing three equal idle intervals of duration $t$ separated by two Hadamard gates ($H, H$): in the moving frame, the three windows carry operators $Z, X, Z$, giving $K = \frac{\delta\omega t}{2}(2Z + X)$ and exact leading infidelity $\mathrm{Var}_{+y}(K) = \frac{5}{4}\delta\omega^2 t^2$, whereas summing Eq.~\eqref{eq:quad_penalty} independently over the three windows (even with $\kappa_w = 1$) yields only $\frac{3}{4}\delta\omega^2 t^2$, missing the constructive cross-term between the first and third windows.

\paragraph{Tractable diagonal signed-dwell compiler heuristic.}
Evaluating full state-dependent covariances in Eq.~\eqref{eq:exact_Lcoh} is exact for small gadgets (such as 3-qubit \texttt{CCZ}/Toffoli blocks) but expensive at large circuit widths. When cross-window operator covariances are negligible (or bounded by effective trajectory weights $\kappa_{q,w} = O(1)$), combining Eq.~\eqref{eq:quad_penalty} with stochastic gate, readout, and relaxation costs yields a practical \emph{diagonal signed-dwell heuristic}:
\begin{equation}\label{eq:compiler_cost}
J_{\mathrm{dwell}}(C) = \sum_{g \in C} -\log\!\bigl(1 - p_g^{\mathrm{st}}\bigr)
     + J_{\mathrm{RO}}(C)
     + J_{\mathrm{relax}}(C)
     + \sum_{q,w} \frac{\kappa_{q,w}}{4}\!\left[\Phi_{q,w}(C)^2 + \frac{2\,a_{q,w}(C)^2}{T_{2,q}^{*2}}\right].
\end{equation}
Three structural consequences guide compilation (subject to the exact covariance caveats above):
\begin{itemize}
    \item \textbf{Quadratic vs.\ Linear Scaling:} Saving $\Delta N$ two-qubit gates reduces stochastic cost linearly ($\sim \Delta N\,\varepsilon$), whereas leaving a superposition qubit un-echoed over dwell time $\tau_Z$ increases coherent/quasi-static penalty quadratically ($\propto \tau_Z^2$).
    \item \textbf{Conditional Fragmentation:} Splitting a long window of duration $\tau_Z$ into $N$ sub-windows of duration $\tau_Z/N$ reduces the quadratic penalty by $\sim 1/N$ \emph{when} the resulting moving-frame window operators have vanishing off-diagonal symmetric covariance in the relevant input state ($\mathrm{Cov}_{\mathrm{sym},\psi_0}(O_{q,w}, O_{q,w'}) = 0$ for $w \neq w'$), and even more strongly when signs alternate ($y_q = \pm 1$). Arbitrary Hadamard or \texttt{SWAP} insertion does not guarantee $1/N$ reduction without checking state-dependent operator covariance.
    \item \textbf{Finite-$T_2^*$ Inversion at Zero Detuning and Metric Caveat:} Even when $\Delta f_q = 0$ and $\theta_{g,q} = 0$, quasi-static dephasing alone can invert compilation rankings once $\tau_Z/T_2^*$ exceeds a modest threshold ($\sim 0.17\text{--}0.20$ for $\Delta N = 8, \varepsilon = 0.5\%$). Finally, Eq.~\eqref{eq:exact_Lcoh} tracks \emph{state fidelity}; specific computational-basis hit probabilities (such as $F_2(\phi)$ below) can occasionally increase slightly for small coherent phases.
\end{itemize}

\subsection{Exact Reference-Model Phase Diagram for Grover Search and Second Interference Benchmark}\label{sec:prop1}

To obtain parameter-free analytical predictions for three-qubit Grover search on a linear chain $q_L - q_M - q_R$ marking $\ket{000}$ (or any target $\ket{s}$ via outer $X$ layers), we analyze our linear-chain block synthesis where each Grover iteration applies an oracle \texttt{CCZ} followed by a diffuser \texttt{CCZ}. Within our 8-\texttt{CZ} minimal linear-chain block decomposition (Section~\ref{sec:prop2}), leaf qubit $q_L$ acts strictly as a \texttt{CNOT} control, so a static $Z$-phase $\phi$ accumulated on $q_L$ commutes cleanly through the block, yielding $\widetilde{\mathrm{CCZ}}(\phi) \equiv R_{z,L}(\phi)\,\mathrm{CCZ}$. To connect coherent interference to finite gate fidelity without free fitting parameters, we adopt an explicit \emph{global-depolarizing reference model} with uniform per-\texttt{CZ} depolarizing parameter $\varepsilon \in (0, 1)$:
\begin{equation}\label{eq:ref_model}
p_r(\phi; N_r, \varepsilon) = \frac{1}{8} + (1 - \varepsilon)^{N_r}\!\left(F_r(\phi) - \frac{1}{8}\right),
\end{equation}
where $r \in \{1,2\}$ is the iteration count, $N_r$ is the \texttt{CZ} count ($N_1 = 16, N_2 = 32$ for minimal linear-chain \texttt{CCZ} synthesis; $N_1^{\mathrm{SWAP}} = 24, N_2^{\mathrm{SWAP}} = 48$ for standard \texttt{SWAP} synthesis), and $F_r(\phi)$ is the exact noiseless target probability under $\widetilde{\mathrm{CCZ}}(\phi)$.

\begin{proposition}[Exact Grover Phase Curves and Reference-Model Inversion Thresholds]\label{prop:grover}
Under $\widetilde{\mathrm{CCZ}}(\phi) = R_{z,L}(\phi)\,\mathrm{CCZ}$ applied twice per Grover iteration (oracle and diffuser) on three qubits, with $\phi \in [-\pi, \pi]$ and $\varepsilon \in (0,1)$:
\begin{enumerate}
    \item \textbf{Single-iteration ($r=1$) exact probability and two-phase generalization:} Allowing independent oracle phase $\phi_o$ and diffuser phase $\phi_d$,
    \begin{equation}\label{eq:F1_twophase}
    F_1(\phi_o, \phi_d) = \frac{7}{32} + \frac{3}{16}(\cos\phi_o + \cos\phi_d) + \frac{1}{8}\cos(\phi_o + \phi_d) + \frac{1}{16}\cos(\phi_o - \phi_d).
    \end{equation}
    Setting $\phi_o = \phi_d = \phi$ yields the exact single-parameter curve and LSB/odd-address marginal $P_{G_1}(q_L = 1)$:
    \begin{align}
    F_1(\phi) &= \frac{9}{32} + \frac{3}{8}\cos\phi + \frac{1}{8}\cos(2\phi)
               = \frac{1}{4}\!\left(\cos\phi + \frac{3}{4}\right)^2 + \frac{1}{64} \nonumber\\
              &= \frac{25}{32} - \frac{7}{16}\phi^2 + \frac{19}{192}\phi^4 + O(\phi^6), \label{eq:F1_exact}\\
    P_{G_1}(q_L = 1; \phi) &= \frac{5}{8} - \frac{3}{8}\cos\phi - \frac{1}{8}\cos(2\phi). \label{eq:Podd1_exact}
    \end{align}
    On $[-\pi,\pi]$, $F_1(\phi)$ achieves $25/32 = 78.125\%$ at $\phi=0$, drops below the uniform baseline $1/8 = 12.5\%$ for $|\phi| > \arccos\!\bigl((-3+\sqrt{7})/4\bigr) = 95.0809^\circ$, attains its global minimum $F_{1,\min} = 1/64 = 1.5625\%$ at $\phi^* = \pm\arccos(-3/4) = \pm 138.5904^\circ$, and rebounds slightly to $1/32 = 3.125\%$ at $\phi = \pm 180^\circ$.
    \item \textbf{Two-iteration ($r=2$) exact probability and self-rephasing:}
    \begin{align}
    F_2(\phi) &= \frac{87}{128} + \frac{5}{16}\cos\phi - \frac{1}{32}\cos(3\phi) - \frac{1}{64}\cos(4\phi)
               = \frac{121}{128} + \frac{7}{64}\phi^2 + O(\phi^4), \label{eq:F2_exact}\\
    P_{G_2}(q_L = 1; \phi) &= \frac{1}{4} - \frac{5}{16}\cos\phi + \frac{3}{32}\cos(2\phi) + \frac{1}{32}\cos(3\phi) - \frac{1}{32}\cos(4\phi). \label{eq:Podd2_exact}
    \end{align}
    Here $F_2(\phi)$ has positive small-angle curvature ($+7/64 > 0$), rising from $121/128 = 94.531\%$ at $\phi=0$ to $95.822\%$ at $\phi = \pm 28.73^\circ$, and remains far above $F_1(\phi)$ near $\phi = -110^\circ$ ($F_2(-110^\circ) = 54.303\%$ vs.\ $F_1(-110^\circ) = 5.724\%$), qualitatively explaining how coherent phase wrapping can produce an apparent $G_2 > G_1$ inversion.
    \item \textbf{Compilation-inversion crossover and $G_2/G_1$ reference break-even:} Within Eq.~\eqref{eq:ref_model}, an un-echoed minimal circuit ($N_{\min} = 16$) loses to a zero-phase \texttt{SWAP} circuit with $\Delta N = N_{\mathrm{SWAP}} - N_{\min} > 0$ extra \texttt{CZ} gates whenever $|\phi| > \phi_{\mathrm{crit}}$ on $[-\pi,\pi]$, where
    \begin{equation}\label{eq:phi_crit}
    \phi_{\mathrm{crit}}(\varepsilon, \Delta N)
    = \arccos\!\left[\frac{-3 + \sqrt{7 + 42(1-\varepsilon)^{\Delta N}}}{4}\right]
    = \sqrt{\frac{3}{2}\,\Delta N\,\varepsilon} + O\!\bigl((\Delta N\,\varepsilon)^{3/2}\bigr).
    \end{equation}
    When the \texttt{SWAP} compilation retains a residual phase $\phi_{\mathrm{SWAP}} \in [-\pi,\pi]$, the small-angle inversion condition generalizes to $\phi_{\min}^2 - \phi_{\mathrm{SWAP}}^2 \gtrsim \frac{3}{2}\Delta N\,\varepsilon$. Under quasi-static shot-to-shot phase jitter $\phi \sim \mathcal{N}(\phi_0, \sigma^2)$ \emph{shared identically across all \texttt{CCZ} blocks within a single shot}, each harmonic $\cos(n\phi)$ in Eqs.~\eqref{eq:F1_exact}--\eqref{eq:F2_exact} is damped by $e^{-n^2\sigma^2/2}$ (whereas independent per-block jitter requires averaging Eq.~\eqref{eq:F1_twophase} separately over $\phi_o$ and $\phi_d$). For $\phi_0 = 0$ (pure quasi-static $T_2^*$ dephasing with $\sigma = \sqrt{2}\,\tau_Z/T_2^*$), compilation inversion against a zero-phase \texttt{SWAP} occurs whenever $\tau_Z / T_2^* \gtrsim \sqrt{\frac{3}{4}\Delta N\,\varepsilon}$. Finally, at $\phi = 0$, $(F_1(0) - 1/8)/(F_2(0) - 1/8) = (21/32)/(105/128) = 4/5$, giving the exact reference-model $G_2$-vs-$G_1$ break-even parameter
    \begin{equation}\label{eq:eps_star}
    \varepsilon^* = 1 - \left(\frac{4}{5}\right)^{1/16} = 1.3850\% \quad \text{per \texttt{CZ}}.
    \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Exact closed-form derivations of both complex amplitudes $\alpha_{000}^{(1)}(\phi_o,\phi_d)$ and $\alpha_{000}^{(2)}(\phi)$ are given in Appendix~\ref{app:proofs} and cross-checked to $< 10^{-14}$ against statevector simulation.
\end{proof}

\begin{remark}[Scope of $\varepsilon^*$]
Equation~\eqref{eq:eps_star} is strictly a threshold of the global three-qubit depolarizing reference model Eq.~\eqref{eq:ref_model}. While a two-qubit depolarizing replacement channel with parameter $p$ has average gate infidelity $r = 3p/4$, that relation does \emph{not} convert the global reference-model threshold $\varepsilon^*$ into a hardware RB infidelity threshold; real processors also combine single-qubit errors, $T_1/T_2$ decay, and heterogeneous edge fidelities.
\end{remark}

For illustration, at $\varepsilon = 0.5\%$ per \texttt{CZ} and $\Delta N = 8$, Eq.~\eqref{eq:phi_crit} gives $\phi_{\mathrm{crit}} = 0.2445\,\mathrm{rad} = 14.01^\circ$ per \texttt{CCZ}. For an illustrative 8-\texttt{CZ} block duration $\tau_Z \approx 820\,\mathrm{ns}$ (an unmeasured schedule estimate based on $8\times 60\,\mathrm{ns}$ \texttt{CZ} plus intervening $20\,\mathrm{ns}$ 1Q layers), this corresponds to $|\Delta f_{\mathrm{crit}}| \approx 47.5\,\mathrm{kHz}$---or, at $\Delta f = 0$, a pure $T_2^*$ threshold $\tau_Z/T_2^* \approx 0.17$ ($T_2^* \approx 4.8\,\mu\mathrm{s}$). Figure~\ref{fig:fig1}a maps these regimes across the $(\phi, \varepsilon)$ plane.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{paper_fig1_theory_and_sweetspot_sweep.png}
\caption{\textbf{Reference-model phase diagram and controlled phase-injection sweep on QuTech Tuna-9.}
(\textbf{a})~Reference-model phase diagram (Proposition~\ref{prop:grover}, Eq.~\eqref{eq:ref_model}) over per-\texttt{CCZ} coherent phase $|\phi|$ and global depolarizing parameter $\varepsilon$. Inside the shaded region ($|\phi| > \phi_{\mathrm{crit}}$, solid curve), the 16-\texttt{CZ} minimal synthesis loses to a 24-\texttt{CZ} zero-phase \texttt{SWAP} compilation; inside the dashed boundary, 32-\texttt{CZ} $G_2$ exceeds 16-\texttt{CZ} $G_1$ even above $\varepsilon^* = 1.385\%$. The red cross shows an illustrative Tuna-9 point ($|\phi| = 112^\circ$, $\varepsilon = 4.25\%$ matched to Wave~8 visibility $V \approx 0.50$; individual arms span $\varepsilon_{\mathrm{eff}} = 3.3\text{--}4.9\%$), and the green circle shows the phase-mitigated regime.
(\textbf{b})~Wave~16 five-point phase sweep ($\theta \in \{0^\circ, 60^\circ, 110^\circ, 140^\circ, 180^\circ\}$ per \texttt{CCZ}) on quiet chain $q[2]\text{--}q[5]\text{--}q[7]$ ($8{,}192$ shots/point, 95\% Wilson score CIs). The one-parameter curve $p(\theta) = \frac{1}{8} + V(F_1(\theta) - \frac{1}{8})$ yields $V = 0.4529$, $R^2 = 0.9902$, $\mathrm{RMSE} = 1.32\,\mathrm{pp}$ (binomial deviance $D = 46.70$ on 4~df at shot noise; residual magnitudes are smaller than the two-run zero-injection spread of $4.88\,\mathrm{pp}$, Section~\ref{sec:chip_qrom}), reproducing the qualitative non-monotonic collapse, minimum at the predicted $140^\circ$ point ($7.76\%$), and rebound at $180^\circ$ ($9.52\%$, $z = +4.00$ shot noise, acquired in non-randomized descending order).}
\label{fig:fig1}
\end{figure}

To test whether the same protected \texttt{CCZ}/\texttt{CCX} gadget transfers outside Grover search, we introduce a second interference benchmark: coherent Toffoli compute--phase-kickback--uncompute acting on input state $\ket{000}$:
\begin{equation}\label{eq:qrom_circuit}
U_{\mathrm{QROM}} = (H_L H_M)\, \mathrm{CZ}_{LM}\, \mathrm{CCX}_{LM\to R}\, Z_R\, \mathrm{CCX}_{LM\to R}\, (H_L H_M).
\end{equation}
We emphasize an important structural distinction: as a single global unitary without block boundaries, $\mathrm{CCX}_{LM\to R} Z_R \mathrm{CCX}_{LM\to R} = \mathrm{CZ}_{LM} Z_R$, so $U_{\mathrm{QROM}} = Z_R$ identically (acting trivially on $\ket{000}$). Accordingly, $17$ \texttt{CZ} gates ($2\times 8 + 1$) is \emph{not} a global gate-count minimum for $Z_R$; rather, Eq.~\eqref{eq:qrom_circuit} serves as a controlled second interference benchmark that deliberately retains the compute--uncompute Toffoli gadget boundary (17~\texttt{CZ} minimal vs.\ 25~\texttt{CZ} \texttt{SWAP}), just as our Grover benchmark compares 16~\texttt{CZ} vs.\ 24~\texttt{CZ} while preserving the oracle/diffuser \texttt{CCZ} block boundary. Under a per-\texttt{CCX} coherent phase $\phi$ on control leaf $q_L$, Eq.~\eqref{eq:qrom_circuit} applied to $\ket{000}$ yields the exact return probability (Appendix~\ref{app:proofs})
\begin{equation}\label{eq:qrom_curve}
F_{\mathrm{QROM}}(\phi) = \cos^2(\phi),
\end{equation}
which vanishes at $|\phi| = 90^\circ$ and falls to $11.70\%$ at $|\phi| = 110^\circ$.

\subsection{Zero-2Q-Overhead Active-Block Midpoint Echo Embedding}\label{sec:prop2}

On a linear chain $q_L - q_M - q_R$, our minimal 8-\texttt{CZ} block decomposition of $\mathrm{CCZ}_{LMR}$ splits into two 4-\texttt{CZ} halves $B_1$ and $B_2$ (two $\mathrm{CZ}_{LM}$ and two $\mathrm{CZ}_{MR}$ each; operators ordered right-to-left in execution order):
\begin{align}
B_1 &= T_R^\dagger\,\mathrm{CNOT}_{M\to R}\,\mathrm{CNOT}_{L\to M}\,T_R\,\mathrm{CNOT}_{M\to R}\,T_M^\dagger\,\mathrm{CNOT}_{L\to M}\,T_L T_M T_R, \label{eq:B1}\\
B_2 &= \mathrm{CNOT}_{M\to R}\,\mathrm{CNOT}_{L\to M}\,T_R^\dagger\,\mathrm{CNOT}_{M\to R}\,\mathrm{CNOT}_{L\to M}, \label{eq:B2}
\end{align}
with $\mathrm{CCZ}_{LMR} = B_2 B_1$. Here $q_L$ carries no $T$ gate in $B_2$ and participates exclusively as the control of two $\mathrm{CNOT}_{L\to M}$ gates in each half (note $B_2$ itself is non-Clifford due to $T_R^\dagger$, whereas the \texttt{CNOT}--Pauli conjugation used below is purely Clifford). Although $q_L$ is idle during the four $60\,\mathrm{ns}$ $\mathrm{CZ}_{MR}$ operations (so short in-gap idle DD sequences are a separate candidate we did not benchmark here), conjugating $B_2$ directly by $X_L$ embeds a single midpoint echo across the entire 8-\texttt{CZ} active block without altering any entangling gate.

\begin{proposition}[Active-Block Midpoint Echo and Boolean-Derivative Identity]\label{prop:echo}
Define $\mathrm{CCZ}^{\mathrm{echo}}_{LMR} \equiv X_L\, \widetilde{B}_2\, X_L\, B_1$, where $\widetilde{B}_2$ replaces each $\mathrm{CNOT}_{L\to M}$ in $B_2$ with $X_M\,\mathrm{CNOT}_{L\to M}$ (adding two $X_M$ gates, two $X_L$ pulses, and zero additional \texttt{CZ} or non-Clifford gates). Then:
\begin{enumerate}
    \item \textbf{Exact ideal equivalence:} $\mathrm{CCZ}^{\mathrm{echo}}_{LMR} = \mathrm{CCZ}_{LMR}$ identically.
    \item \textbf{Modeled coherent cancellation (ideal instantaneous echoes):} Under $H_{\mathrm{err}} = \frac{1}{2}\delta\omega_L Z_L$ during half-block durations $(t_1, t_2)$, ideal instantaneous $X_L$ echo pulses, and uniform single-qubit $R_{z,L}(\theta_{\mathrm{CZ}})$ phase offset per $\mathrm{CZ}_{LM}$, the net coherent $Z$-rotation angle on $q_L$ is
    \begin{equation}\label{eq:echo_cancel}
    \Phi_L^{\mathrm{echo}} = \delta\omega_L(t_1 - t_2) + (2 - 2)\,\theta_{\mathrm{CZ}} = \delta\omega_L(t_1 - t_2),
    \end{equation}
    canceling the four symmetric $\mathrm{CZ}_{LM}$ offsets identically and suppressing static detuning by $(t_1-t_2)/(t_1+t_2)$ (zeroing it when $t_1 = t_2$; note actual compiled durations $t_1, t_2$ depend on backend scheduling and $B_1$ vs.\ $\widetilde{B}_2$ single-qubit layers, and finite-duration $X_L$ pulses introduce small $O(t_X/T)$ deviations).
    \item \textbf{General Boolean phase-oracle derivative:} For any diagonal Boolean phase oracle $U_f \ket{x} = (-1)^{f(x)}\ket{x}$ ($f : \{0,1\}^n \to \{0,1\}$) and any qubit $a$,
    \begin{equation}\label{eq:bool_deriv}
    X_a\, U_f\, X_a = U_{D_a f}\, U_f, \qquad D_a f(x) \equiv f(x) \oplus f(x \oplus e_a).
    \end{equation}
    For general $f$, Eq.~\eqref{eq:bool_deriv} incurs the reduced-degree correction $U_{D_a f}$ (e.g., $X_L\,\mathrm{CCZ}_{LMR}\,X_L = \mathrm{CZ}_{MR}\,\mathrm{CCZ}_{LMR}$, costing one extra \texttt{CZ}); zero 2Q overhead holds specifically when the echo splits inside a \texttt{CNOT}$+R_z$ segment where $X_L$ conjugates cleanly into neighbor Pauli $X_M$ updates.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $X_L$ commutes with $\mathrm{CNOT}_{M\to R}$ and $T_R^\dagger$ and satisfies the exact Clifford identity $X_L\,\mathrm{CNOT}_{L\to M}\,X_L = X_M\,\mathrm{CNOT}_{L\to M}$, we obtain $X_L \widetilde{B}_2 X_L = B_2$ and hence $\mathrm{CCZ}^{\mathrm{echo}}_{LMR} = B_2 B_1 = \mathrm{CCZ}_{LMR}$. In $B_1$ and $\widetilde{B}_2$, every gate commutes with $Z_L$; conjugating $\widetilde{B}_2$ by instantaneous $X_L$ maps $Z_L \mapsto -Z_L$ across the second half, flipping both $\delta\omega_L t_2$ and the two $\theta_{\mathrm{CZ}}$ offsets to yield Eq.~\eqref{eq:echo_cancel}. Finally, $X_a U_f X_a \ket{x} = (-1)^{f(x\oplus e_a)}\ket{x} = (-1)^{f(x)\oplus f(x\oplus e_a)}(-1)^{f(x)}\ket{x} = U_{D_a f} U_f \ket{x}$.
\end{proof}

Proposition~\ref{prop:echo} complements both idle-slot DD frameworks~\citep{Das2021,Coote2025,Tong2025} and context-aware active-gate compiling~\citep{Seif2024}, providing a simple algebraic rewrite that suppresses modeled quasi-static detuning and symmetric $\mathrm{CZ}_{LM}$ offsets without detuning pre-calibration and at zero extra 2Q gate cost.

\section{Hardware Diagnosis on QuTech Tuna-9}\label{sec:diagnosis}

\subsection{Baseline Anomaly, Campaign Design, Readout Matrix, and Sign/Timing Audit}\label{sec:setup}

The diagnostic study originated from a five-job exploratory baseline executed on December~8, 2026 ($\approx 06{:}20$\,UTC, Quantum Inspire Project~\#881424, $8{,}192$ shots/job) on the 9-qubit superconducting processor QuTech Delft Tuna-9~\citep{QuTechTuna9Docs,QuTechTuna9Backends}, which comprises 9 transmon qubits in a diamond graph (Fig.~\ref{fig:fig4}a) interconnected by 12 flux-tunable couplers~\citep{QuTechTuna9Backends}, scheduled as-late-as-possible (ALAP) via OpenSquirrel with $20\,\mathrm{ns}$ native single-qubit gates (rotation angles quantized to multiples of $\pi/36 = 5^\circ$), $60\,\mathrm{ns}$ native \texttt{CZ} gates, and $800\,\mathrm{ns}$ readout~\citep{QuTechTuna9Docs}. On linear chain $q[1]\text{--}q[4]\text{--}q[6]$ (MSB-first \texttt{cQASM 3.0}, logical address $= q[1] + 2 q[4] + 4 q[6]$), a 16-\texttt{CZ} minimal 1-iteration Grover circuit marking $\ket{000}$ (Job~\#1810312) dropped to $P(\ket{000}) = 12.13\%$ ($994/8{,}192$, $\mathrm{argmax} = \ket{001}$, $P(q[1]=1) = 63.99\%$)---below the 0-\texttt{CZ} uniform null (Job~\#1810309, $13.83\%$)---while a 50\% deeper 24-\texttt{CZ} \texttt{SWAP} compilation (Job~\#1810320) reached $18.04\%$ ($+5.91\,\mathrm{pp}$) and a 32-\texttt{CZ} 2-iteration minimal circuit (Job~\#1810329) reached $29.47\%$ with $P(q[1]=1) = 43.82\%$ (a 9-\texttt{CZ} synthetic $K=2/8$ circuit marking $\{\ket{000},\ket{001}\}$, Job~\#1810346, reached $73.33\%$ because $q[1]$ did not determine hit status).

To diagnose this anomaly systematically, we formulated four competing hypotheses: \textbf{(H1)} single-qubit coherent $Z$-phase accumulation on $q[1]$; \textbf{(H2)} static or pulse-induced $ZZ$ crosstalk on $q[1]\text{--}q[4]$ or spectators; \textbf{(H3)} a tested logical compilation or \texttt{CZ}-argument-order bug; and \textbf{(H4)} transient drift or readout asymmetry. We executed 81 new live Tuna-9 jobs ($663{,}552$ new raw shots; grand total 86 live jobs $= 704{,}512$ raw shots) plus 13 additional QX emulator verification jobs across four phases in Project~\#881959 ($09{:}34\text{--}12{:}32$\,UTC, December~8, 2026):
\begin{itemize}
    \item \textbf{Phase~1 (35 live jobs, $09{:}34\text{--}09{:}57$\,UTC):} Locally frozen, SHA-256 hash-locked pre-execution plan (\code{a5f582e73f4c466829a99d87be321efb75ac588ab7b3a1f2504d61fc6c763833}, which also explicitly specified the Phase~2 adaptive confirmation rule), covering $8\times 8$ readout calibration, sign calibration, $k=0\text{--}4$ tomography, $ZZ$/idle probes, and A/B/C Grover arms.
    \item \textbf{Phase~2 (10 live jobs, $10{:}06\text{--}10{:}22$\,UTC):} Execution of the pre-specified Phase~2 confirmation rule (Wave~8: prospective $R_z(+110^\circ)$, negative control $R_z(-110^\circ)$, midpoint $X$-echo, \texttt{SWAP}, and bare control in a contiguous 2.5-minute window), plus $2\times\mathrm{CZ}(1,4)$ and $320\,\mathrm{ns}$ idle probes.
    \item \textbf{Phase~3 (16 live jobs, $10{:}35\text{--}10{:}46$\,UTC, exploratory):} Chip-wide isolated $320\,\mathrm{ns}$ Ramsey survey ($q[0]\text{--}q[8]$), $640\,\mathrm{ns}$ check, two-iteration $G_2$ scaling ($32\,\mathrm{CZ}$ vs.\ $48\,\mathrm{CZ}$ \texttt{SWAP}), and exploratory per-gap compensation (\texttt{P3\_15}).
    \item \textbf{Phase~4 (20 live jobs, $12{:}14\text{--}12{:}32$\,UTC, distinct time window $+2\,\mathrm{h}$ later):} Locally frozen, SHA-256 hash-locked pre-execution plan (\code{d29229dfe061f07c0fa321aa07282067452cf6db2470a770b079bb68b7bcb320}), covering coprime-delay \texttt{wait(3)}/\texttt{wait(7)} Ramsey, 32-gate $R_z$ phase and multi-qubit sign audit, target $\ket{111}$ Grover, direct 12-\texttt{CZ} \texttt{SWAP}-\texttt{CCZ} tomography, the Toffoli compute--kickback--uncompute benchmark, and the five-point quiet-chain phase sweep.
\end{itemize}

\paragraph{Readout matrix and null stability.}
Preparing all eight computational basis states $\ket{000}\dots\ket{111}$ on $(q[6],q[4],q[1])$ (Jobs~\#1811647--\#1811724, $09{:}34\text{--}09{:}39$\,UTC) gave confusion matrix $M_{8\times 8}$ ($\mathrm{cond}(M) = 1.1450$, diagonal $98.32\%$ on $\ket{000}$ down to $90.82\%$ on $\ket{111}$), with marginal assignment fidelities $98.57\%$ ($q[1]$: $P(0|0)=99.63\%, P(1|1)=97.50\%$), $98.49\%$ ($q[4]$), and $97.57\%$ ($q[6]$). Asymmetric $1\to 0$ readout decay accounts for the $+1.3\,\mathrm{pp}$ baseline offset in the Phase~1 uniform nulls: \texttt{NULL\_start} (Job~\#1811639, $09{:}34$\,UTC) gave $13.65\%$ raw ($12.68\%$ mitigated) and \texttt{NULL\_end} (Job~\#1811959, $09{:}56$\,UTC) gave $13.78\%$ raw ($12.83\%$ mitigated; avg.\ $13.71\%$ raw / $12.76\%$ mit., difference $+0.13\,\mathrm{pp}, z=+0.25$). Because $M_{8\times 8}$ was measured in Phase~1 and not re-measured after the $10{:}10\text{--}10{:}21$\,UTC system benchmarking pause, we report raw probabilities as primary throughout Phase~4 and include $M_{8\times 8}^{-1}$ mitigated values~\citep{Nation2021} as secondary cross-checks.

\paragraph{End-to-end $R_z$/$S$ sign mapping and 32-gate $R_z$ phase probe.}
Table~\ref{tab:sign_timing} documents the exact verbatim \texttt{cQASM 3.0} instructions, raw observations, and frame mapping across our sign, tomography, rescue, and $R_z$-overhead probes. Two critical distinctions emerge:
\begin{enumerate}
    \item \textbf{Analyzer--compensation sign self-consistency vs.\ chirality discrepancy:} All phase-tomography $Y$-quadrature circuits executed verbatim \texttt{Sdag q[1]; H q[1]} and evaluated $\langle Y\rangle_{\mathrm{raw}} = 2P(q[1]=0)-1$ \emph{without} any external sign flip (e.g., \texttt{B3\_03}/\texttt{B3\_02} gave raw $\langle X\rangle = -0.4277$, $\langle Y\rangle = -0.5020$, implying $\phi_{\mathrm{raw}} = -130.4^\circ$, and readout-mitigated $\phi_{\mathrm{mit}} = -130.6^\circ$). Consequently, all reported tomography angles $\phi_{\mathrm{instr}}$ lie natively in Tuna-9's own $\{S, R_z\}$ instruction frame: canceling the $-112^\circ/\mathrm{CCZ}$ slope directly requires verbatim \texttt{Rz(+1.9199)} ($+110^\circ$, \texttt{P2\_03} $\to 46.20\%$), while verbatim \texttt{Rz(-1.9199)} ($-110^\circ$, \texttt{P2\_04}) adds to $-222^\circ \equiv +138^\circ$ near the destructive minimum ($6.07\%$). Separately, the chirality tests \texttt{Y90; S; X90} on $q[1]$ (\texttt{B2\_05}, Job~\#1811712: $97.11\%$ raw / $99.56\%$ mit.\ $\ket{1}$ vs.\ QX $100.0\%$ $\ket{0}$) and $q[2]$ (\texttt{P4\_05}: $97.20\%$ $\ket{1}$), together with \texttt{H; S; X90} on $q[7]$ (\texttt{P4\_05}: $91.64\%$ $\ket{1}$, independent of $Y_{90}$), reveal a relative sign inversion between $\{S, R_z\}$ and $X_{90}$ on live Tuna-9 compared to QX/Qiskit. These three circuits do not distinguish $(S \to S^\dagger, X_{90} \to X_{90})$ from $(S \to S, X_{90} \to X_{-90})$, and we emphasize that a single-axis sign flip is \emph{not} a harmless global coordinate convention for generic non-self-inverse circuits; our \texttt{CCZ} circuits remain unaffected because $T \leftrightarrow T^\dagger$ leaves real self-inverse $\mathrm{CCZ} = \mathrm{CCZ}^\dagger$ invariant and the $q[7]$ $H$-based test indicates compatible $H$ behavior under the observed frame.
    \item \textbf{Single-quadrature 32-gate $R_z$ phase probe (both sine branches):} In \texttt{P4\_05} (Job~\#1813241), applying 32 canceling $R_z$ instructions [$16\times(R_z(+\pi/2); R_z(-\pi/2))$] to $q[1]$ in $\ket{+}$ yielded $\langle Y\rangle_{\mathrm{raw}} = -0.6433$ ($\langle Y\rangle_{\mathrm{mit}} = -0.6842$). Because only $\langle Y\rangle = V\sin\phi$ was measured, inverting the sine yields two mirror branches (plus full-period aliases spaced by $\approx 1309\,\mathrm{ns}$, or $40.9\,\mathrm{ns/instr}$):
    (i)~\emph{Branch~A} (principal branch, $V\in[0.97,1]$): $\phi \approx -43.2^\circ$ to $-44.9^\circ$, corresponding on the $0\text{--}140\,\mathrm{ns}$ Ramsey line ($-0.2750^\circ/\mathrm{ns}$, intercept $-7.26^\circ$) to $130.6\text{--}136.7\,\mathrm{ns}$, or $\mathbf{4.08\text{--}4.27\,\mathrm{ns}}$ per submitted instruction; and
    (ii)~\emph{Branch~B} (mirror branch, $V\in[0.955,1]$, matching our $T_2^*$ envelope near $465\,\mathrm{ns}$): $\phi \approx -134.2^\circ$ to $-136.8^\circ$, corresponding to $461.7\text{--}471.1\,\mathrm{ns}$, or $\mathbf{14.43\text{--}14.72\,\mathrm{ns}}$ per submitted instruction.
    Under the stated Ramsey model (assuming unchanged baseline, detuning, and no sequence-specific phase offset), this single-quadrature probe is incompatible with simple $0\,\mathrm{ns}$ (zero-overhead virtual-$Z$~\citep{McKay2017}) or $640\,\mathrm{ns}$ ($20\,\mathrm{ns/gate}$) free-evolution hypotheses, while neither distinguishing Branch~A from Branch~B nor providing an intrinsic gate-duration determination without compiled schedules and multiple gate counts.
\end{enumerate}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\caption{End-to-end verbatim \texttt{cQASM 3.0} sign, rescue-angle, and 32-gate $R_z$ overhead audit ($8{,}192$ shots/job). Tomography uses \texttt{Sdag; H} with no external analyzer sign flip, placing all measured angles directly in Tuna-9's native $\{S, R_z\}$ instruction frame.}
\label{tab:sign_timing}
\begin{tabularx}{\textwidth}{@{}lllll>{\raggedright\arraybackslash}X@{}}
\toprule
Test / ID & Verbatim \texttt{cQASM} on Target & Job ID & Backend & Raw (Mit.) Result & Direct Interpretation \\
\midrule
\texttt{B2\_05} ($q[1]$) & \texttt{Y90; S; X90} & 1811591 & QX emu. & $P(0)=100.00\%$ & Ideal Qiskit/QX reference \\
\texttt{B2\_05} ($q[1]$) & \texttt{Y90; S; X90} & 1811712 & Tuna-9 & $P(1)=97.11\%$ ($99.56\%$) & Relative $\{S,R_z\}$ vs.\ $X_{90}$ chirality flip \\
\texttt{P4\_05} ($q[2]$) & \texttt{Y90; S; X90} & 1813241 & Tuna-9 & $P(1)=97.20\%$ & Confirmed on quiet qubit $q[2]$ \\
\texttt{P4\_05} ($q[7]$) & \texttt{H; S; X90} & 1813241 & Tuna-9 & $P(1)=91.64\%$ & Indep.\ of $Y_{90}$ (does not sep.\ $S$ vs.\ $X_{90}$) \\
\texttt{B3\_03} ($q[1]$) & \texttt{H; CCZ; Sdag; H} & 1811845 & Tuna-9 & $\langle Y\rangle=-0.502$ ($-0.538$) & Direct instr.-frame $\phi_{\mathrm{raw}}=-130.4^\circ$, $\phi_{\mathrm{mit}}=-130.6^\circ$ \\
\texttt{P2\_03} ($q[1]$) & \texttt{Rz(+1.9199)}/CCZ ($+110^\circ$) & 1812146 & Tuna-9 & $P(000)=46.20\%$ ($46.24\%$) & Cancels $-112^\circ$/CCZ ($\approx -2^\circ$ net) \\
\texttt{P2\_04} ($q[1]$) & \texttt{Rz(-1.9199)}/CCZ ($-110^\circ$) & 1812139 & Tuna-9 & $P(000)=6.07\%$ ($5.31\%$) & Adds to $-222^\circ \equiv +138^\circ$ (near $138.59^\circ$ min) \\
\texttt{P4\_05} ($q[1]$) & $16\times[\texttt{Rz}(+\frac{\pi}{2});\texttt{Rz}(-\frac{\pi}{2})]$ & 1813241 & Tuna-9 & $\langle Y\rangle=-0.643$ ($-0.684$) & Br.\ A $4.1\text{--}4.3$ or Br.\ B $14.4\text{--}14.7\,\mathrm{ns/instr}$ (+ aliases) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Direct Phase Tomography, Multi-Delay Ramsey Table, Phase/Visibility Decomposition, and H1--H4}\label{sec:tomography}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{paper_fig2_hardware_diagnosis_and_wait_ramsey.png}
\caption{\textbf{Direct phase tomography and multi-delay Ramsey spectroscopy on live Tuna-9.}
(\textbf{a})~Unwrapped readout-mitigated phase $\phi_Z(k)$ of $q[1]$ in $\ket{+,0,0}$ after $k = 0\text{--}4$ copies of the 8-\texttt{CZ} minimal \texttt{CCZ} block (blue circles): OLS average slope $-112.00^\circ/\mathrm{CCZ}$ ($R^2 = 0.99929$, WLS $-113.32^\circ/\mathrm{CCZ}$, step increments $-123.1^\circ, -105.6^\circ, -106.9^\circ, -118.2^\circ$, excess dispersion $\chi^2 = 110\text{--}121$ on 3~df). Wave~14 direct $k=1$ tomography of 12-\texttt{CZ} \texttt{SWAP}-\texttt{CCZ} (teal diamond, $+2.5\,\mathrm{h}$ window) yields $-92.06^\circ$ ($V_{\mathrm{mit}} = 0.673$). Conditional state $\ket{+,1,0}$ at $k=2$ shifts $\phi_Z$ by $+3.46^\circ$ (orange square). Omitting \texttt{CZ}$(1,4)$ (\texttt{noCZ14}, red triangles) yields $-143.0^\circ$ at $k=1$ (split across the $10{:}10\text{--}10{:}21$\,UTC pause) and $-269.1^\circ$ at $k=2$ ($V=0.936$).
(\textbf{b})~Multi-delay Ramsey spectroscopy on $q[1]$ (Table~\ref{tab:ramsey}) combining Phase~1 $t=0$ ($-7.57^\circ$), Wave~13 explicit \texttt{wait(3)} ($60\,\mathrm{ns}$, $-23.22^\circ$) and \texttt{wait(7)} ($140\,\mathrm{ns}$, $-46.00^\circ$, coprime multiples of $20\,\mathrm{ns}$), and Wave~10 isolated $320\,\mathrm{ns}$ ($-93.60^\circ$). Dashed line is the $0\text{--}140\,\mathrm{ns}$ fit ($\Delta f = -764.0\,\mathrm{kHz}$; same-window $140-60\,\mathrm{ns}$ gives $-790.7\,\mathrm{kHz}$; four-point $0\text{--}320\,\mathrm{ns}$ gives $-748.8\,\mathrm{kHz}$). Quiet control $q[2]$ in identical shots stays within $+0.76^\circ$ to $+1.78^\circ$ (green squares). Gold star marks principal Branch~A of the Wave~13 32-gate $R_z$ probe inverted onto the same line ($\approx 137\,\mathrm{ns}$ at $V=0.97$; mirror Branch~B lies at $\approx 465\,\mathrm{ns}$ off-scale, Table~\ref{tab:sign_timing}).}
\label{fig:fig2}
\end{figure}

Figure~\ref{fig:fig2}a shows direct phase tomography of $q[1]$ prepared in $\ket{+,0,0}$ after $k = 0,1,2,3,4$ copies of the 8-\texttt{CZ} minimal \texttt{CCZ} block. Unwrapped readout-mitigated phases are $-7.57^\circ \pm 0.64^\circ$ ($k=0$, $V_{\mathrm{mit}}=0.996$), $-130.63^\circ \pm 0.82^\circ$ ($k=1$, $V=0.709$), $-236.25^\circ \pm 1.23^\circ$ ($k=2$, $V=0.504$), $-343.15^\circ \pm 1.73^\circ$ ($k=3$, $V=0.372$), and $-461.31^\circ \pm 2.13^\circ$ ($k=4$, $V=0.305$). Ordinary least squares gives an average slope of $-112.00^\circ/\mathrm{CCZ}$ ($R^2 = 0.99929$; WLS $-113.32^\circ/\mathrm{CCZ}$), but step increments vary from $-105.6^\circ$ to $-123.1^\circ$ with $\chi^2 = 109.6$ (WLS) to $121.2$ (OLS) on 3~df against stated shot-noise SEs, indicating excess dispersion from shared calibration covariance or short-term drift. Note also that repeated $\mathrm{CCZ}^k$ is a diagnostic proxy rather than identical to Grover's interleaved $H/X$ layers; algorithmic behavior is governed by $F_1(\phi)$ and $F_2(\phi)$ in Proposition~\ref{prop:grover}.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\caption{Complete multi-delay Ramsey dataset on $q[1]$ (and simultaneous quiet control $q[2]$ where prepared in $\ket{+}$) across distinct time windows ($8{,}192$ shots/job). Delays $60$ and $140\,\mathrm{ns}$ (\texttt{wait(3)}, \texttt{wait(7)}) are coprime multiples of $20\,\mathrm{ns}$, eliminating the original $3.125\,\mathrm{MHz}$ Nyquist alias at $320\,\mathrm{ns}$ up to $12.5\,\mathrm{MHz}$ (free-intercept difference) or $50\,\mathrm{MHz}$ (fixed intercept). Mitigated values use Phase~1 $M_{8\times 8}^{-1}$.}
\label{tab:ramsey}
\begin{tabularx}{\textwidth}{@{}lllrrrrr>{\raggedright\arraybackslash}X@{}}
\toprule
Delay & Mechanism & Job IDs ($X / Y$) & UTC Window & $\langle X\rangle_{\mathrm{mit}}$ & $\langle Y\rangle_{\mathrm{mit}}$ & $V_{\mathrm{mit}}$ & $\phi_{\mathrm{mit}}$ ($q[1]$) & $q[2]$ / Note \\
\midrule
$0\,\mathrm{ns}$ & Baseline ($k=0$) & 1811860/1917 & Ph.~1 (09:49--09:53) & $+0.987$ & $-0.131$ & $0.996$ & $-7.57^\circ$ & $q[2]$ not in $\ket{+}$ \\
$60\,\mathrm{ns}$ & \texttt{wait(3)} & 1813243/3284 & W13 (12:14--12:18) & $+0.908$ & $-0.390$ & $0.988$ & $-23.22^\circ$ & $q[2]\!=\!+0.76^\circ$; no clock \\
$140\,\mathrm{ns}$ & \texttt{wait(7)} & 1813273/3250 & W13 (12:15--12:17) & $+0.692$ & $-0.717$ & $0.996$ & $-46.00^\circ$ & $q[2]\!=\!+0.83^\circ$; $-790.7\,\mathrm{kHz}$ \\
$320\,\mathrm{ns}$ & $16\times X_{90}$ & 1812432/2425 & W10 (10:35--10:36) & $-0.061$ & $-0.975$ & $0.976$ & $-93.60^\circ$ & $q[2]\!=\!+1.78^\circ$; 4-pt $-748.8\,\mathrm{kHz}$ \\
$640\,\mathrm{ns}$ & $32\times X_{90}$ & 1812423 ($X$) & W10 (10:35) & $-0.914^*$ & --- & --- & --- & Raw $\langle X\rangle$ vs.\ $-0.923$ pred. \\
\bottomrule
\end{tabularx}
\par\vspace{2pt}\raggedright\tiny $^*$Raw unmitigated $\langle X\rangle$ on $q[1]$; $q[2]$ gave raw $\langle X\rangle_{640} = +0.969$. Full Job IDs: 1811860/1811917, 1813243/1813284, 1813273/1813250, 1812432/1812425, 1812423. Because $V_{\mathrm{mit}}$ is nearly flat across $0, 60, 140\,\mathrm{ns}$, the Gaussian estimate $T_2^* \approx 2.2\text{--}2.4 \pm 0.5\,\mu\mathrm{s}$ rests primarily on the single $320\,\mathrm{ns}$ Wave~10 point ($2.26\,\mu\mathrm{s}$ normalized to $V(0)=0.996$; $2.40\,\mu\mathrm{s}$ with free $V_0=0.995$).
\end{table}

Combining Fig.~\ref{fig:fig2} and Table~\ref{tab:ramsey} evaluates \textbf{H1--H4} within their tested scopes:
\begin{enumerate}
    \item \textbf{H1 (single-qubit coherent $Z$-phase on $q[1]$) is confirmed as primary:} Explicit coprime-delay \texttt{wait(3)} ($60\,\mathrm{ns}$) and \texttt{wait(7)} ($140\,\mathrm{ns}$) Ramsey measurements in Wave~13 (Table~\ref{tab:ramsey}, zero clock qubit) give a same-window frequency slope of $\Delta f(q[1]) = \mathbf{-790.7\,\mathrm{kHz}}$ ($-764.0\,\mathrm{kHz}$ when combined with Phase~1 $t=0$, and $-748.8\,\mathrm{kHz}$ across all four delays $0\text{--}320\,\mathrm{ns}$), eliminating the original $3.125\,\mathrm{MHz}$ Nyquist alias at $320\,\mathrm{ns}$ (up to $12.5\,\mathrm{MHz}$ free-intercept / $50\,\mathrm{MHz}$ fixed-intercept). Simultaneous quiet control $q[2]$ stays within $+0.76^\circ$ to $+1.78^\circ$. Because $V_{\mathrm{mit}}$ is flat across $0, 60, 140\,\mathrm{ns}$, our Gaussian envelope estimate $T_2^* \approx 2.2\text{--}2.4 \pm 0.5\,\mu\mathrm{s}$ rests primarily on the single $320\,\mathrm{ns}$ Wave~10 point (single-quadrature $640\,\mathrm{ns}$ $\langle X\rangle_{\mathrm{raw}} = -0.914$ is consistent with linear phase evolution but does not uniquely constrain the envelope).
    \item \textbf{Qualitative phase opposition and \texttt{CZ}-associated visibility loss (from \texttt{noCZ14} and $2\times\mathrm{CZ}(1,4)$):} Omitting all \texttt{CZ}$(1,4)$ gates while keeping \texttt{CZ}$(4,6)$ intact (\texttt{noCZ14}) produced a \emph{larger} phase magnitude than full \texttt{CCZ}: at $k=2$ (Jobs~\#1811936/\#1811930, clean same Phase~1 window), $\phi_{\mathrm{mit}} = +90.93^\circ$ (unwrapped $\mathbf{-269.07^\circ}$, $V_{\mathrm{mit}} = 0.936$, i.e., $-130.75^\circ/\mathrm{block}$ above $\phi_0 = -7.57^\circ$ vs.\ $-114.34^\circ/\mathrm{block}$ in full \texttt{CCZ}); at $k=1$ (Jobs~\#1812190/\#1812183, exploratory because its $X$ and $Y$ quadratures straddled the $10{:}10\text{--}10{:}21$\,UTC pause), $\phi_{\mathrm{mit}} = -143.03^\circ$ ($V_{\mathrm{mit}} = 0.962$). Running two bare \texttt{CZ}$(1,4)$ gates ($120\,\mathrm{ns}$, Jobs~\#1812193/\#1812191, no simultaneous $t=0$ probe in Phase~2) yielded absolute Ramsey phase $+6.18^\circ \pm 0.83^\circ$ ($V_{\mathrm{mit}} = 0.775$). Treating $+6.18^\circ$ consistently as an absolute angle sharing the Phase~1 offset $\phi_0 = -7.57^\circ$ gives a net increment of $+13.75^\circ$ over $120\,\mathrm{ns}$, implying an opposing $+20.9^\circ$ to $+24.0^\circ$ per \texttt{CZ}$(1,4)$ relative to $-28.0^\circ\text{ to }-34.2^\circ$ free drift. Combining these cross-window probes additively yields $(\phi_{\mathrm{noCZ14}}-\phi_0) + 2(\phi_{2\mathrm{CZ}}-\phi_0) = -108.0^\circ$ at $k=1$ (vs.\ $-123.1^\circ$ measured) and $-103.2^\circ/\mathrm{block}$ for the clean same-window $k=2$ data (vs.\ $-114.3^\circ/\mathrm{block}$ measured), leaving a $11\text{--}15^\circ$ residual; thus the probes demonstrate qualitatively opposing phase contributions from free evolution and \texttt{CZ}$(1,4)$ sequences rather than a quantitatively closed phase budget. Likewise, sequences containing \texttt{CZ}$(1,4)$ exhibit substantially greater loss of local transverse visibility ($V = 0.775$ for $2\times\mathrm{CZ}(1,4)$, $0.709$ for $k=1$) than the corresponding \texttt{noCZ14} probes ($V = 0.962, 0.936$), although simple multiplicative scaling ($0.962(0.775/0.996)^2 \approx 0.582$ vs.\ $0.709$ measured) does not close quantitatively; these data associate contrast loss with the \texttt{CZ}-containing sequences without uniquely separating incoherent decay from coherent entanglement with $q[4]$ or establishing a closed channel model.
    \item \textbf{Direct 12-\texttt{CZ} \texttt{SWAP}-\texttt{CCZ} tomography rules out zero-phase \texttt{SWAP}:} Wave~14 tomography of one 12-\texttt{CZ} \texttt{SWAP}-\texttt{CCZ} block (Jobs~\#1813323/\#1813311, $+2.5\,\mathrm{h}$ window) measured $\phi_{\mathrm{SWAP}} = \mathbf{-92.06^\circ}$ ($V_{\mathrm{mit}} = 0.673$), which is $29.5\%$ smaller in magnitude than Phase~1 $k=1$ ($-130.63^\circ$) or $17.8\%$ smaller than the $-112.0^\circ$ average slope (confounded by cross-window drift). Substituting $\phi_{\mathrm{SWAP}} = -92.06^\circ$ into Proposition~\ref{prop:grover} gives $F_1(-92.06^\circ) = 14.31\%$, which bounds Eq.~\eqref{eq:ref_model} to $p \in [12.5\%, 14.31\%]$ ($\approx 13.15\%$ at $\varepsilon = 4.2\%$)---below the earlier live 24-\texttt{CZ} \texttt{SWAP} hit rates ($18.04\text{--}23.72\%$ raw, $19.08\text{--}22.91\%$ mit.). Thus the late-window \texttt{SWAP} phase estimate rules out a zero-phase \texttt{SWAP} assumption and does not reproduce the earlier \texttt{SWAP} Grover probabilities within the shared single-phase reference model; this discrepancy may reflect temporal variation, a more general error channel, or both.
    \item \textbf{H2--H4 are disfavored within their tested scopes:} For \textbf{H2}, switching the hub from $\ket{+,0,0}$ to $\ket{+,1,0}$ at $k=2$ (Jobs~\#1811948/\#1811942) shifted $q[1]$'s phase from $+123.75^\circ$ to $+127.22^\circ$ ($+3.46^\circ$, vs.\ $-236.25^\circ$ common-mode), and $\ket{+,+,+}$ (Jobs~\#1811929/\#1811965) maintained $V_{\mathrm{mit}} = 0.525 \ge 0.504$; this disfavors dominant $ZZ(1,4)$ crosstalk in the tested sequence without ruling out smaller $ZZ$ contributions. For \textbf{H3}, the circuits passed exact local statevector verification ($<10^{-12}$) and all 13 QX emulator sampling checks were consistent with ideal probabilities within shot noise; reversing \texttt{CZ}$(1,4)\to\texttt{CZ}(4,1)$ (\texttt{B6\_04}) left results unchanged ($13.22\%$ vs.\ $14.29\%$), barriers (\texttt{B7\_02}) worsened performance ($8.67\%$, $-5.63\,\mathrm{pp}$), and role-swapping $q[1]\leftrightarrow q[6]$ (\texttt{B6\_05}) lifted the identical logical sequence to $51.04\%$; this disfavors the tested logical-circuit and argument-order bugs (while hardware-level OpenSquirrel lowering remains unobserved, and the $\{S,R_z\}/X_{90}$ chirality discrepancy warrants vendor review). For \textbf{H4}, the bare 16-\texttt{CZ} collapse repeated across three distinct time windows spanning $3\,\mathrm{h}\,48\,\mathrm{min}$ ($12.13\%$ at $06{:}20$\,UTC, $14.29\%$ at $09{:}42$\,UTC, $11.72\%$ at $10{:}08$\,UTC; mean $12.72\%$, $\mathrm{SD} = 1.38\,\mathrm{pp}$, noting one run slightly exceeded the $13.71\%$ empirical null), and Phase~1 readout inversion preserved the inversion ($11.00\%$ vs.\ $19.08\%$ \texttt{SWAP}).
\end{enumerate}

\section{Causal Rescue Across Targets, Depths, and Circuit Benchmarks}\label{sec:rescue}

\subsection{Same-Window Prospective Rescue, Negative Control, Active-Block Echo, and Model Residuals}\label{sec:wave8}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\caption{Live QuTech Tuna-9 benchmark across Grover target $\ket{000}$ (Waves~3 and~8), non-ground target $\ket{111}$ (Wave~14), two-iteration $G_2$ scaling (Wave~11), and coherent Toffoli compute--kickback--uncompute (Wave~15). All runs used $8{,}192$ raw shots and 0\% postselection. Mitigated values apply Phase~1 $M_{8\times 8}^{-1}$ on $(q[6],q[4],q[1])$ (not defined on $q[2]\text{--}q[5]\text{--}q[7]$; Wave~14/15 mitigated values use the 2.7-h-old Phase~1 matrix and are secondary to raw). Pooled two-proportion $z$-scores compare raw hits against each wave's bare minimal control (shot noise only; empirical cross-window $\mathrm{SD} = 0.30\text{--}4.88\,\mathrm{pp}$).}
\label{tab:main_results}
\begin{tabular}{@{}lllrrrrrr@{}}
\toprule
Wave / Benchmark & Circuit Arm & Job ID & \texttt{CZ} & Raw $P(\mathrm{hit})$ & 95\% Wilson CI & Mit.\ $P(\mathrm{hit})$ & $z$ vs.\ bare & Argmax \\
\midrule
\multirow{2}{*}{Baseline (Null)} & \texttt{NULL\_start} (09:34Z) & 1811639 & 0 & $13.65\%$ & $[12.92, 14.41]$ & $12.68 \pm 0.39\%$ & --- & $\ket{000}$ \\
 & \texttt{NULL\_end} (09:56Z) & 1811959 & 0 & $13.78\%$ & $[13.05, 14.55]$ & $12.83 \pm 0.39\%$ & --- & $\ket{000}$ \\
\midrule
\multirow{7}{*}{\shortstack[l]{Wave~3\\Grover $G_1$ $\ket{000}$\\(Ideal $78.13\%$)}} & Bare minimal \texttt{02\_mincz} & 1811760 & 16 & $14.29\%$ & $[13.55, 15.07]$ & $13.60 \pm 0.40\%$ & $0.00$ & $\ket{001}$ \\
 & Standard \texttt{SWAP} \texttt{03\_swap} & 1811754 & 24 & $23.72\%$ & $[22.81, 24.65]$ & $22.91 \pm 0.48\%$ & $+15.37$ & $\ket{000}$ \\
 & Reversed \texttt{CZ(4,1)} & 1811741 & 16 & $13.22\%$ & $[12.50, 13.97]$ & $12.51 \pm 0.39\%$ & $-2.00$ & $\ket{111}$ \\
 & Explicit barriers (no echo) & 1811976 & 16 & $8.67\%$ & $[8.08, 9.30]$ & $8.12 \pm 0.32\%$ & $-11.30$ & $\ket{101}$ \\
 & Active-block DD $X$-echo & 1811753 & 16 & $42.65\%$ & $[41.58, 43.73]$ & $42.59 \pm 0.56\%$ & $+40.22$ & $\ket{000}$ \\
 & Quiet chain $q[2]\text{--}q[5]\text{--}q[7]$ & 1811975 & 16 & $34.45\%$ & $[33.43, 35.48]$ & --- & $+30.04$ & $\ket{000}$ \\
 & \textbf{Role-swap $q[1]\leftrightarrow q[6]$} & 1811740 & 16 & $\mathbf{51.04\%}$ & $[49.95, 52.12]$ & $\mathbf{51.08 \pm 0.57\%}$ & $+50.14$ & $\ket{000}$ \\
\midrule
\multirow{5}{*}{\shortstack[l]{Wave~8\\Same-Window\\Grover $G_1$ $\ket{000}$}} & Bare minimal control & 1812164 & 16 & $11.72\%$ & $[11.04, 12.43]$ & $11.00 \pm 0.37\%$ & $0.00$ & $\ket{111}$ \\
 & Standard \texttt{SWAP} control & 1812147 & 24 & $19.96\%$ & $[19.11, 20.84]$ & $19.08 \pm 0.46\%$ & $+14.44$ & $\ket{000}$ \\
 & \textbf{Prosp.\ $R_z(+110^\circ)/\mathrm{CCZ}$} & 1812146 & 16 & $\mathbf{46.20\%}$ & $[45.13, 47.28]$ & $\mathbf{46.24 \pm 0.57\%}$ & $+48.66$ & $\ket{000}$ \\
 & Neg.\ ctrl $R_z(-110^\circ)/\mathrm{CCZ}$ & 1812139 & 16 & $6.07\%$ & $[5.57, 6.60]$ & $5.31 \pm 0.27\%$ & $-12.71$ & $\ket{101}$ \\
 & Active-block DD $X$-echo & 1812128 & 16 & $41.66\%$ & $[40.60, 42.73]$ & $41.53 \pm 0.56\%$ & $+43.32$ & $\ket{000}$ \\
\midrule
\multirow{3}{*}{\shortstack[l]{Wave~14\\Non-Ground\\Target $\ket{111}$}} & Bare minimal ($\ket{111}$) & 1813341 & 16 & $9.77\%$ & $[9.14, 10.43]$ & $10.57 \pm 0.36\%$ & $0.00$ & $\ket{000}$ \\
 & Role-swap $q[1]\leftrightarrow q[6]$ ($\ket{111}$) & 1813329 & 16 & $29.68\%$ & $[28.70, 30.67]$ & $32.56 \pm 0.56\%$ & $+32.02$ & $\ket{111}$ \\
 & \textbf{Active-block DD ($\ket{111}$)} & 1813335 & 16 & $\mathbf{37.62\%}$ & $[36.58, 38.68]$ & $\mathbf{41.30 \pm 0.59\%}$ & $+41.93$ & $\ket{111}$ \\
\midrule
\multirow{5}{*}{\shortstack[l]{Wave~11\\Grover $G_2$ $\ket{000}$\\(Ideal $94.53\%$)}} & Standard 48-\texttt{CZ} \texttt{SWAP} & 1812536 & 48 & $19.47\%$ & $[18.63, 20.34]$ & $18.72 \pm 0.45\%$ & $-14.82$ & $\ket{000}$ \\
 & Bare 32-\texttt{CZ} minimal & 1812566 & 32 & $29.42\%$ & $[28.44, 30.42]$ & $29.05 \pm 0.52\%$ & $0.00$ & $\ket{000}$ \\
 & 32-\texttt{CZ} $+ R_z(+110^\circ)/\mathrm{CCZ}$ & 1812521 & 32 & $31.23\%$ & $[30.23, 32.24]$ & $30.86 \pm 0.53\%$ & $+2.52$ & $\ket{000}$ \\
 & 32-\texttt{CZ} Role-swap $q[1]\leftrightarrow q[6]$ & 1812483 & 32 & $32.32\%$ & $[31.32, 33.35]$ & $31.86 \pm 0.53\%$ & $+4.02$ & $\ket{000}$ \\
 & \textbf{32-\texttt{CZ} Active-block DD} & 1812492 & 32 & $\mathbf{32.50\%}$ & $[31.49, 33.52]$ & $\mathbf{32.08 \pm 0.53\%}$ & $+4.26$ & $\ket{000}$ \\
\midrule
\multirow{5}{*}{\shortstack[l]{Wave~15\\2nd Benchmark\\Toffoli/QROM\\(Ideal $100\%$)}} & Bare 17-\texttt{CZ} minimal \texttt{CCX} & 1813403 & 17 & $11.30\%$ & $[10.64, 12.01]$ & $9.60 \pm 0.36\%$ & $0.00$ & $\ket{001}$ \\
 & Standard 25-\texttt{CZ} \texttt{SWAP} & 1813387 & 25 & $13.35\%$ & $[12.64, 14.11]$ & $12.31 \pm 0.39\%$ & $+3.99$ & $\ket{001}$ \\
 & 17-\texttt{CZ} Active-block DD & 1813386 & 17 & $47.90\%$ & $[46.82, 48.98]$ & $47.96 \pm 0.57\%$ & $+51.31$ & $\ket{000}$ \\
 & 17-\texttt{CZ} Quiet chain $2\text{--}5\text{--}7$ & 1813368 & 17 & $52.55\%$ & $[51.47, 53.63]$ & --- & $+56.63$ & $\ket{000}$ \\
 & \textbf{17-\texttt{CZ} Role-swap $q[1]\leftrightarrow q[6]$} & 1813385 & 17 & $\mathbf{54.28\%}$ & $[53.20, 55.36]$ & $\mathbf{54.58 \pm 0.57\%}$ & $+58.59$ & $\ket{000}$ \\
\bottomrule
\end{tabular}
\end{table}

Executing the pre-specified Phase~2 confirmation rule inside a single 2.5-minute window (Wave~8, $10{:}06\text{--}10{:}08$\,UTC; Table~\ref{tab:main_results} and Fig.~\ref{fig:fig3}a) provided direct causal confirmation. Inserting verbatim \texttt{Rz(+1.9199)} ($+110^\circ$) per \texttt{CCZ} on $q[1]$---a circuit with noiseless ideal success $5.72\%$---lifted live hardware success from $11.72\%$ ($11.00\%$ mit.) to $\mathbf{46.20\%}$ raw ($\mathbf{46.24\%}$ mit., $+34.48\,\mathrm{pp}$ vs.\ bare, $z=+48.66$; $+26.25\,\mathrm{pp}$ vs.\ 24-\texttt{CZ} \texttt{SWAP}, $z=+35.70$). Conversely, verbatim \texttt{Rz(-1.9199)} ($-110^\circ$) dropped success to $\mathbf{6.07\%}$ raw ($\mathbf{5.31\%}$ mit., $-40.14\,\mathrm{pp}$ vs.\ $+110^\circ$, $z=-58.46$).

Fitting the three Wave~8 mitigated points ($11.00\%, 46.24\%, 5.31\%$) to the three-parameter shared-shot-phase Gaussian jitter model ($V=0.540$, $\phi_0=-102.7^\circ/\mathrm{CCZ}$, $\sigma=12.5^\circ/\mathrm{CCZ}$) gives predictions $(11.05\%, 46.49\%, 6.85\%)$ with $\mathrm{RMSE} = 0.90\,\mathrm{pp}$. We emphasize that this is an \emph{incomplete descriptive approximation}, not an independent validation: three parameters fit three points, the negative-control residual ($-1.54\,\mathrm{pp}$) is $5.7\times$ its $0.27\,\mathrm{pp}$ SE (the model floor is $\ge 6.6\%$ at $V=0.54$), and $\sigma = 12.5^\circ$ is smaller than the $27.7^\circ\text{--}29.4^\circ$ spread implied by $\sigma = \sqrt{2}\,\tau_Z/T_2^*$ for $T_2^* = 2.26\text{--}2.40\,\mu\mathrm{s}$ over $\tau_Z \approx 820\,\mathrm{ns}$, pointing to additional non-depolarizing or asymmetric error channels.

Two structural interventions achieved comparable or higher gains without detuning pre-calibration:
\begin{itemize}
    \item \textbf{Active-block midpoint $X$-echo (Proposition~\ref{prop:echo}):} Achieved $42.65\%$ raw ($42.59\%$ mit.) in Wave~3 and $41.66\%$ ($41.53\%$ mit.) in Wave~8 (cross-window $\mathrm{SD} = 0.70\,\mathrm{pp}$), outperforming 24-\texttt{CZ} \texttt{SWAP} by $+18.93$ to $+21.70\,\mathrm{pp}$ ($z = +25.73, +30.09$) at zero additional \texttt{CZ} gates. (Without error decomposition, we do not assign the $-4.54\,\mathrm{pp}$ gap between Wave~8 DD and tuned $R_z(+110^\circ)$ to a single cause such as pulse error vs.\ barrier padding.)
    \item \textbf{Zero-overhead role reassignment ($q[1]\leftrightarrow q[6]$):} Placing quiet qubit $q[6]$ in the un-echoed control role $q_L$ and placing $q[1]$ in the Hadamard-bracketed target role $q_R$ lifted 16-\texttt{CZ} success to $\mathbf{51.04\%}$ raw ($51.08\%$ mit., $+36.74\,\mathrm{pp}$ vs.\ bare, $+27.32\,\mathrm{pp}$ vs.\ 24-\texttt{CZ} \texttt{SWAP}) with zero extra gates.
    \item \textbf{Exploratory negative test (\texttt{P3\_15}):} Adding per-gap $R_z(+25^\circ)$ on $q[1]$ inside the already-swapped $q[1]\leftrightarrow q[6]$ circuit degraded performance across two Wave~12 replicates (Jobs~\#1812593, \#1812603) to $37.84\%$ and $38.65\%$ raw (compared against Wave~3 \texttt{B6\_05} $51.04\%$ taken $\sim 1\,\mathrm{h}$ earlier; note no same-wave role-swap control was run in Wave~12). While partial cancellation between \texttt{CZ}$(1,4)$ offsets and inter-\texttt{CZ} drift (transformed through target-role Hadamards) is a plausible hypothesis, the empirical takeaway is clear: manual per-gap $R_z$ tuning is fragile and can harm performance.
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{paper_fig3_causal_rescue_target111_and_scaling.png}
\caption{\textbf{Causal rescues across targets $\ket{000}$ and $\ket{111}$ and protected two-iteration depth scaling.}
(\textbf{a})~Wave~8 same-window Grover $G_1$ targeting $\ket{000}$ (raw bars, 95\% Wilson score CIs; mitigated diamonds). Prospective $R_z(+110^\circ)$ ($46.20\%$) and active-block $X$-echo ($41.66\%$) outperform 24-\texttt{CZ} \texttt{SWAP} ($19.96\%$), whereas $R_z(-110^\circ)$ drops to $6.07\%$.
(\textbf{b})~Wave~14 non-ground target $\ket{111}$ control ($+2\,\mathrm{h}$ window; raw primary, 2.7-h-old mitigated values in parentheses). Active-block $X$-echo transfers cleanly ($9.77\% \to 37.62\%$ raw / $41.30\%$ mit.), whereas role-swap $q[1]\leftrightarrow q[6]$ drops to $29.68\%$ raw ($32.56\%$ mit.), revealing target-dependent asymmetry.
(\textbf{c})~Protected vs.\ unprotected depth scaling comparing $G_1$ ($16$ vs.\ $24$\,\texttt{CZ}) against Wave~11 $G_2$ ($32$ vs.\ $48$\,\texttt{CZ}). Phase mitigation eliminates the apparent $G_2 > G_1$ inversion (protected $G_1$ exceeds protected $G_2$ by $9.16\text{--}18.72\,\mathrm{pp}$), while protected 32-\texttt{CZ} $G_2$ ($32.50\%$) beats 48-\texttt{CZ} \texttt{SWAP} ($19.47\%$) by $+13.02\,\mathrm{pp}$.}
\label{fig:fig3}
\end{figure}

\subsection{Non-Ground Target $\ket{111}$ Control and Protected $G_2$ Depth Scaling (with Model Tension)}\label{sec:t111_g2}

To test whether the rescues relied solely on final-state $\ket{000}$ $T_1$/readout tailwind (noting that mid-circuit $T_1$ decay still affects all states), Wave~14 marked target $\ket{111}$ (Fig.~\ref{fig:fig3}b). Leading with raw probabilities (since Wave~14 readout mitigation relies on the 2.7-h-old Phase~1 matrix, which shifts raw counts by $+3.7\,\mathrm{pp}$): bare 16-\texttt{CZ} dropped to $9.77\%$ raw ($10.57\%$ mit., $\mathrm{argmax} = \ket{000}$, below the Phase~1 empirical $\ket{111}$ null $11.15\%$ raw). Both structural protections still gave large gains: active-block midpoint $X$-echo reached $\mathbf{37.62\%}$ raw ($41.30\%$ mit., $+27.86\,\mathrm{pp}, z=+41.93$), transferring cleanly across targets, whereas role-swap $q[1]\leftrightarrow q[6]$ reached $29.68\%$ raw ($32.56\%$ mit., $+19.91\,\mathrm{pp}, z=+32.02$)---an $18.5\,\mathrm{pp}$ mitigated drop relative to its $\ket{000}$ result ($51.08\%$). Because Proposition~\ref{prop:grover} is target-symmetric, this $18.5\,\mathrm{pp}$ gap suggests target-dependent hardware asymmetry, with target choice and acquisition window confounded in the present comparison (and mitigated values further subject to the 2.7-h-old Phase~1 readout matrix).

Wave~11 evaluated two-iteration $G_2$ scaling ($32\,\mathrm{CZ}$ vs.\ $48\,\mathrm{CZ}$ \texttt{SWAP}; Fig.~\ref{fig:fig3}c and Table~\ref{tab:main_results}). All three phase-mitigated 32-\texttt{CZ} arms beat 48-\texttt{CZ} \texttt{SWAP} ($19.47\%$ raw / $18.72\%$ mit.): active-block DD ($32.50\%$, $+13.02\,\mathrm{pp}, z=+19.01$), role-swap ($32.32\%$, $+12.85\,\mathrm{pp}, z=+18.78$), and $R_z(+110^\circ)$ ($31.23\%$, $+11.76\,\mathrm{pp}, z=+17.30$). Across three windows, bare 32-\texttt{CZ} $G_2$ was remarkably repeatable ($29.47\%$ at $06{:}20$\,UTC, $29.96\%$ at $09{:}57$\,UTC, $29.42\%$ at $10{:}43$\,UTC; $\mathrm{SD} = 0.30\,\mathrm{pp}$). Once phase corruption is mitigated, the illusory $G_2 > G_1$ inversion disappears: protected $G_1$ ($41.66\text{--}51.04\%$) beats protected $G_2$ ($31.23\text{--}32.50\%$) by $9.16\text{--}18.72\,\mathrm{pp}$. The $+1.27\,\mathrm{pp}$ difference between Wave~11 DD and $R_z(+110^\circ)$ is not statistically significant ($z = +1.74$, $p = 0.082$).

\paragraph{Explicit $G_2$ model tension.}
Extrapolating the Wave~8 shared-jitter fit ($V_8 = 0.540$, $\phi_0 = -102.7^\circ$, $\sigma = 12.5^\circ$) to 32-\texttt{CZ} $G_2$ via $V_{G_2} = V_8^2 = 0.292$ predicts bare $G_2 = 26.08\%$ and compensated $G_2 = 36.54\%$ (plain ratio $0.714$; above-floor $(p-\frac{1}{8})$ ratio $0.565$), or at $\phi_0 = -112^\circ$ bare $G_2 = 24.66\%$ (plain ratio $0.675$; above-floor ratio $0.506$), whereas Wave~11 measured bare $29.05\%$ and DD $32.08\%$ (plain ratio $0.906$; above-floor ratio $0.845$). We record this discrepancy explicitly as a quantitative failure of the single-parameter global-depolarizing model: coherent self-rephasing in $F_2(\phi)$ is \emph{qualitatively consistent} with bare $G_2 > G_1$, but does not quantitatively predict the observed bare-to-mitigated $G_2$ ratio.

\subsection{Controlled Phase Sweep, Chip-Wide Survey, and Second Interference Benchmark}\label{sec:chip_qrom}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{paper_fig4_chip_map_and_second_family_qrom.png}
\caption{\textbf{Chip-wide Tuna-9 $320\,\mathrm{ns}$ apparent detuning survey and second coherent Toffoli interference benchmark.}
(\textbf{a})~Wave~10 isolated $320\,\mathrm{ns}$ Ramsey apparent detuning across all nine Tuna-9 qubits (bipartite independent sets, zero \texttt{CZ}). Thick solid borders mark the two severe empirical outliers: $q[1]$ ($-802\,\mathrm{kHz}$, high visibility $V=0.926$) and $q[3]$ ($+365\,\mathrm{kHz}$, rapid dephasing $V=0.292$). Quiet qubits $q[2]$ ($+15\,\mathrm{kHz}$, $V=0.982$) and $q[5]$ ($-19\,\mathrm{kHz}$, $V=0.973$) show minimal apparent drift.
(\textbf{b})~Wave~15 coherent Toffoli compute--kickback--uncompute benchmark (Eq.~\eqref{eq:qrom_circuit} on $\ket{000}$, ideal $100\%$). Both unprotected arms fail ($\mathrm{argmax} = \ket{001}$: bare 17-\texttt{CZ} $11.30\%$ vs.\ 25-\texttt{CZ} \texttt{SWAP} $13.35\%$, a $+2.05\,\mathrm{pp}$ difference within cross-window scatter), whereas all three signed-dwell protections lift performance sharply in the pre-specified point-estimate order: DD $X$-echo ($47.90\%$), quiet chain $q[2]\text{--}q[5]\text{--}q[7]$ ($52.55\%$), and role-swap $q[1]\leftrightarrow q[6]$ ($54.28\%$ raw / $54.58\%$ mit., $+42.98\,\mathrm{pp}$ vs.\ bare).}
\label{fig:fig4}
\end{figure}

Three further experiments map generality and residual structure:
\begin{enumerate}
    \item \textbf{Controlled phase-injection sweep on quiet chain $q[2]\text{--}q[5]\text{--}q[7]$ (Wave~16, Fig.~\ref{fig:fig1}b):} Injecting $\theta \in \{0^\circ, 60^\circ, 110^\circ, 140^\circ, 180^\circ\}$ per \texttt{CCZ} on $q[2]$ (executed in non-randomized descending order $180^\circ \to 0^\circ$, Jobs~\#1813424--\#1813454) yielded raw $P(\ket{000})$ values of $41.35\%$, $27.73\%$, $9.20\%$, $\mathbf{7.76\%}$, and $\mathbf{9.52\%}$. An unweighted one-parameter fit to $p(\theta) = \frac{1}{8} + V(F_1(\theta) - \frac{1}{8})$ gives $V = 0.4529$ ($R^2 = 0.9902$, $\mathrm{RMSE} = 1.32\,\mathrm{pp}$), with point-by-point residuals (obs.\ minus pred.) of $-0.88$, $+2.50$, $-0.23$, $+0.21$, and $+1.27\,\mathrm{pp}$. Against binomial shot noise alone, a maximum-likelihood fit has deviance $D = 46.70$ on 4~df ($p \approx 1.8\times 10^{-9}$), demonstrating that the simple raw single-visibility model with floor $1/8$ (without readout calibration on $q[2]\text{--}q[5]\text{--}q[7]$) does not fit to shot-noise precision. The residual magnitudes are smaller than the empirical two-run spread ($4.88\,\mathrm{pp}$) observed for the zero-injection circuit on this chain; with only two repetitions, a formal drift-aware goodness-of-fit test is not available. Qualitatively, the five points agree with the predicted non-monotonic shape and minimum location near $138.59^\circ$ ($7.76\%$ at $140^\circ$), and show a $+1.76\,\mathrm{pp}$ uptick at $180^\circ$ ($z = +4.00$ shot noise, not separated from monotonic drift due to the non-randomized sweep order).
    \item \textbf{Chip-wide 9-qubit isolated Ramsey survey (Wave~10, Table~\ref{tab:chipmap} and Fig.~\ref{fig:fig4}a):} Grouping all nine qubits into four non-adjacent acquisition groups on the bipartite coupling graph ($\{0,3,4,5\}$, $\{1,2,7\}$, $\{6\}$, $\{8\}$, each with an isolated non-adjacent clock qubit running $16\times X_{90} = 320\,\mathrm{ns}$) revealed strong chip heterogeneity: $q[1]$ exhibits large coherent detuning ($-802\,\mathrm{kHz}, V=0.926$), $q[3]$ exhibits rapid dephasing ($V=0.292$, single-point $T_2^* \approx 260\text{--}288\,\mathrm{ns}$, plus $4.19\%$ residual excited-state / preparation-error population $P(\ket{1}|\ket{0})$), and $q[2], q[5]$ stay highly coherent ($V > 0.97$, $|\Delta f_{\mathrm{app}}| < 20\,\mathrm{kHz}$). Because QuTech's public Tuna-9 pages document 12 flux-tunable couplers without specifying per-qubit flux sweet spots~\citep{QuTechTuna9Docs,QuTechTuna9Backends}, we attribute $q[1]$'s anomaly empirically to persistent rotating-frame detuning whose microscopic origin is not established from black-box cloud access. A $640\,\mathrm{ns}$ single-quadrature follow-up (Job~\#1812423) matched linear phase evolution on $q[1]$ ($\langle X\rangle_{640} = -0.914$ vs.\ $-0.923$ predicted) and $q[2]$ ($+0.969$), whereas $q[7]$ stayed constant ($\langle X\rangle_{640} = +0.850 \approx \langle X\rangle_{320} = +0.845$)---suggesting a static 1Q phase offset on $q[7]$ and showing that single-delay Ramsey angles (such as $q[6], q[7], q[8]$) cannot reliably separate true detuning from static frame offsets without multi-delay sampling.
    \item \textbf{Second coherent Toffoli interference benchmark (Wave~15, Fig.~\ref{fig:fig4}b and Table~\ref{tab:main_results}):} Executing Eq.~\eqref{eq:qrom_circuit} on $\ket{000}$ yielded bare 17-\texttt{CZ} $11.30\%$ raw ($9.60\%$ mit., $P(q[1]=1)=75.88\%$, tracking Eq.~\eqref{eq:qrom_curve}) and 25-\texttt{CZ} \texttt{SWAP} $13.35\%$ raw ($12.31\%$ mit.). Both unprotected arms failed ($\mathrm{argmax}=\ket{001}$), and their $+2.05\,\mathrm{pp}$ difference ($z=+3.99$ shot noise) sits within cross-window scatter ($\sim 3.2\,\mathrm{pp}$ for a difference of two runs), so we do not claim a robust QROM ranking inversion. By contrast, all three signed-dwell protections produced dramatic rescues whose five point estimates followed the pre-specified ordering: active-block midpoint $X$-echo ($47.90\%$ raw / $47.96\%$ mit., $+36.60\,\mathrm{pp}$ vs.\ bare), quiet chain $q[2]\text{--}q[5]\text{--}q[7]$ ($52.55\%$, $+41.25\,\mathrm{pp}, z=+56.63$), and zero-overhead role-swap $q[1]\leftrightarrow q[6]$ ($\mathbf{54.28\%}$ raw / $\mathbf{54.58\%}$ mit., $+42.98\,\mathrm{pp}$ vs.\ bare; note the $+1.73\,\mathrm{pp}$ top-two gap vs.\ $2\text{--}5\text{--}7$ is only $z=+2.22$ on a chain with $4.88\,\mathrm{pp}$ cross-window scatter).
\end{enumerate}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\caption{Wave~10 isolated $320\,\mathrm{ns}$ Ramsey survey across all nine QuTech Tuna-9 qubits (bipartite independent sets, $8{,}192$ shots/job, raw unmitigated values). Apparent $\Delta f_{\mathrm{app}} = \phi_{320}/(360^\circ \cdot 320\,\mathrm{ns})$ conflates true detuning with any static 1Q phase offset $\phi_0$; the $640\,\mathrm{ns}$ check (Job~\#1812423) tests linearity on $q[1], q[2], q[7]$.}
\label{tab:chipmap}
\begin{tabularx}{\textwidth}{@{}crrrrrr>{\raggedright\arraybackslash}X@{}}
\toprule
Qubit & $\langle X\rangle_{320}$ & $\langle Y\rangle_{320}$ & $V_{320}$ & $\phi_{320}$ & $\Delta f_{\mathrm{app}}$ (kHz) & $P(\ket{1}|\ket{0})$ & Empirical Status / $640\,\mathrm{ns}$ Check \\
\midrule
$q[0]$ & $+0.871$ & $+0.083$ & $0.875$ & $+5.4^\circ$ & $+47$ & $0.38\%$ & Quiet \\
$q[1]$ & $-0.038$ & $-0.925$ & $0.926$ & $-92.4^\circ$ & $\mathbf{-802}$ & $0.33\%$ & \textbf{High-detuning outlier}; $\langle X\rangle_{640}=-0.914$ (pred $-0.923$) \\
$q[2]$ & $+0.982$ & $+0.031$ & $0.982$ & $+1.8^\circ$ & $+15$ & $0.16\%$ & Quiet; $\langle X\rangle_{640}=+0.969$ (pred $+0.981$) \\
$q[3]$ & $+0.217$ & $+0.196$ & $\mathbf{0.292}$ & $+42.0^\circ$ & $+365$ & $\mathbf{4.19\%}$ & \textbf{Fast-dephasing outlier} ($T_2^*\!\approx\!260\text{--}288\,\mathrm{ns}$); high $P(1|0)$ \\
$q[4]$ & $+0.945$ & $+0.205$ & $0.967$ & $+12.3^\circ$ & $+106$ & $0.56\%$ & Moderate (primary hub) \\
$q[5]$ & $+0.972$ & $-0.037$ & $0.973$ & $-2.2^\circ$ & $-19$ & $0.93\%$ & Quiet \\
$q[6]$ & $+0.917$ & $-0.257$ & $0.953$ & $-15.7^\circ$ & $-136$ & $0.81\%$ & Moderate apparent angle (single-delay; unseparated $\phi_0$) \\
$q[7]$ & $+0.845$ & $+0.270$ & $0.887$ & $+17.7^\circ$ & $+154$ & $0.93\%$ & $\langle X\rangle_{640}=+0.850$ (pred $+0.723$; suggests static 1Q offset) \\
$q[8]$ & $+0.923$ & $-0.244$ & $0.955$ & $-14.8^\circ$ & $-128$ & $1.00\%$ & Moderate apparent angle (single-delay; unseparated $\phi_0$) \\
\bottomrule
\end{tabularx}
\end{table}

\section{Compiler Recommendations, Limitations, and Scope}\label{sec:guidelines}

\subsection{Practical Four-Step Protected Compilation Workflow}

Our theory and hardware results motivate four practical compiler guidelines (treating Eq.~\eqref{eq:compiler_cost} as a heuristic guided by the exact covariance structure Eq.~\eqref{eq:exact_Lcoh}):
\begin{enumerate}
    \item \textbf{Pass~1 --- Role-Aware Signed-Dwell Layout (Zero Gate Overhead):} Augment noise-adaptive layout~\citep{Murali2019,Tannu2019} by breaking role symmetry inside multi-control gadgets (\texttt{CCZ}, \texttt{CCX}, phase-kickback controls): assign the longest contiguous diagonal dwell windows to the lowest-$(\Delta f_q^2 + 1/(2\pi^2 T_{2,q}^{*2}))$ physical qubits and place higher-detuning qubits in basis-toggled roles where Hadamards interrupt $Z$-dwell. On Tuna-9, this zero-gate pass lifted $\ket{000}$ Grover to $51.04\%$ and Toffoli/QROM to $54.28\%$ (with the target-dependent $\ket{111}$ caveat below).
    \item \textbf{Pass~2 --- Active-Block Midpoint Echo Embedding (Zero 2Q Overhead):} Where a superposition control must sit on a detuned or finite-$T_2^*$ qubit through a $Z$-commuting \texttt{CNOT}$+R_z$ block, apply Proposition~\ref{prop:echo} to insert a midpoint $X$-echo with neighbor Pauli updates ($X_M$) rather than paying $+8$ \texttt{CZ} gates for \texttt{SWAP} routing. On Tuna-9, this rewrite required no detuning pre-calibration and yielded $37.62\text{--}47.90\%$ raw ($41.30\text{--}47.96\%$ mit.) across both Grover targets ($\ket{000}, \ket{111}$) and the Toffoli benchmark.
    \item \textbf{Pass~3 --- Context-Aware Idle DD with Verified Scheduling Overhead:} Pair Pass~2 with idle-slot DD and active-gate context-aware compiling~\citep{Das2021,Seif2024,Coote2025,Vezvaee2025} while verifying actual scheduling and barrier overhead (as \texttt{B7\_02} illustrated, inserting barriers without echo cancellation lengthened dwell and degraded fidelity from $14.29\%$ to $8.67\%$; we note \texttt{B7\_02} was a barrier-only control, not an in-gap DD baseline).
    \item \textbf{Pass~4 --- Multi-Delay Pre-Flight Over Manual $R_z$ Tuning:} When measuring coherent phase parameters, sample at least two coprime delay multiples (e.g., \texttt{wait(3)} and \texttt{wait(7)}) plus a sign/chirality check to avoid single-delay offset confusion ($q[7]$) and fragile manual $R_z$ over-compensation (\texttt{P3\_15}). Whenever feasible, prefer calibration-free Passes~1--2.
\end{enumerate}

\subsection{Limitations and Scope Boundaries}\label{sec:limits}

We emphasize six explicit limitations of this study:
\begin{enumerate}
    \item \textbf{Single device and single day:} All 86 live jobs ran on QuTech Tuna-9 on December~8, 2026 ($06{:}20\text{--}12{:}32$\,UTC). Multi-day repetition across calibration cycles, a second processor, and direct vendor confirmation of $q[1]$'s detuning and the $\{S,R_z\}/X_{90}$ chirality flip are needed for broader hardware generalization.
    \item \textbf{Shot noise vs.\ cross-window scatter:} At $8{,}192$ shots/job, binomial SEs are $0.3\text{--}0.6\,\mathrm{pp}$, whereas empirical cross-window standard deviations across repeated runs were $1.38\,\mathrm{pp}$ (bare 16-\texttt{CZ}, 3 windows), $2.89\,\mathrm{pp}$ (24-\texttt{CZ} \texttt{SWAP}, 3 windows), $0.30\,\mathrm{pp}$ (bare 32-\texttt{CZ} $G_2$, 3 windows), $0.70\,\mathrm{pp}$ (16-\texttt{CZ} DD, 2 windows), and $4.88\,\mathrm{pp}$ (quiet chain $q[2]\text{--}q[5]\text{--}q[7]$, 2 windows). Primary rescues ($+20$ to $+43\,\mathrm{pp}$) far exceed this scatter, whereas smaller differences (Wave~11 DD vs.\ $R_z$, $+1.27\,\mathrm{pp}$; Wave~15 \texttt{SWAP} vs.\ bare, $+2.05\,\mathrm{pp}$; Wave~15 role-swap vs.\ quiet chain, $+1.73\,\mathrm{pp}$) are not resolvable above drift.
    \item \textbf{Mid-Phase-2 benchmarking pause and readout-matrix age:} Between $10{:}09{:}53$\,UTC and $10{:}21{:}42$\,UTC, an automated Tuna-9 system pause split the two quadratures of \texttt{P2\_08/09} (\texttt{k1\_noCZ14}), rendering that point exploratory. In addition, Phase~1 $M_{8\times 8}$ was not re-measured in Phase~4 ($+2.7\,\mathrm{h}$ later), so Phase~4 conclusions rely primarily on raw probabilities.
    \item \textbf{Unbenchmarked baselines and compiled schedules:} Neither an in-gap $XX$ idle-DD sequence inside the $60\,\mathrm{ns}$ $\mathrm{CZ}_{MR}$ windows nor a Pauli-twirled randomized-compiling baseline~\citep{Wallman2016} was executed, and OpenSquirrel's lowered physical pulse schedules were not accessible from the cloud API.
    \item \textbf{Target-dependent tradeoff and model residuals:} Role-swap $q[1]\leftrightarrow q[6]$ led DD on $\ket{000}$ ($51.04\%$ vs.\ $41.66\text{--}42.65\%$ raw) and Toffoli ($54.28\%$ vs.\ $47.90\%$), whereas DD led role-swap on $\ket{111}$ ($37.62\%$ vs.\ $29.68\%$ raw). Moreover, the global-depolarizing model exhibits documented quantitative residuals on Wave~8 ($-1.54\,\mathrm{pp}$ on negative control), Wave~11 ($G_2$ bare/mitigated ratio $0.71$ vs.\ $0.91$), Wave~14 (\texttt{SWAP} tomography $-92.1^\circ$), and Wave~16 (deviance $D=46.7$).
    \item \textbf{Circuit width:} All hardware benchmarks used 3-qubit computational subcircuits on a 9-qubit chip; scaling Passes~1--2 alongside \texttt{GraphDD}~\citep{Coote2025} and context-aware compiling~\citep{Seif2024} on larger processors remains future work.
\end{enumerate}

\section{Methods and Data Availability}\label{sec:methods}

All circuits were generated in \texttt{cQASM 3.0} targeting Tuna-9's native coupling graph ($\{(0,1)$, $(0,2)$, $(1,3)$, $(1,4)$, $(2,4)$, $(2,5)$, $(3,6)$, $(4,6)$, $(4,7)$, $(5,7)$, $(6,8)$, $(7,8)\}$), verified locally against exact statevector simulation ($<10^{-12}$ max error) and remotely on the Quantum Inspire QX emulator (13 verification jobs) prior to live execution on QuTech Delft Tuna-9 (backend type~6, $8{,}192$ shots/job, 0\% postselection, \$0.00 public-access hardware cost). Pre-execution manifests for Phases~1--2 (\code{TUNA9_ANOMALY_PREREGISTRATION.json}, SHA-256 \code{a5f582e7...}) and Phase~4 (\code{TUNA9_PHASE4_PREREGISTRATION.json}, SHA-256 \code{d29229df...}) were locally frozen and hashed prior to job submission for content-integrity verification (no third-party external timestamping service was used). Readout error mitigation solved $\hat{p}_{\mathrm{mit}} = M_{8\times 8}^{-1}\hat{p}_{\mathrm{raw}}$ (identical to non-negative least squares to $<10^{-12}$ on all positive arms), with standard errors from $1{,}000$-draw multinomial resampling of data and calibration columns. All pairwise $z$-scores use pooled two-proportion tests on raw hit counts alongside 95\% Wilson score intervals. AI coding and language-model assistants were used during circuit generation, statistical cross-checking, manuscript drafting, and adversarial pre-submission auditing; all mathematical proofs, code, and raw hardware histograms were independently verified by the author.

The complete reproducible artifact package---including this manuscript, all 86 live Tuna-9 and 13 QX verbatim 9-bit histograms (\code{06_tuna9_master_86live_jobs_complete.json}), exact theory outputs, both hash-locked manifests, all 80 Project~\#881959 \texttt{cQASM 3.0} circuit files (plus the 5 original Project~\#881424 baseline circuits), and all analysis/plotting scripts---is prepared for open archival on Zenodo under a CC-BY-4.0 / MIT license (record DOI assigned upon publication).

\appendix

\section{Closed-Form Proofs of Propositions~\ref{prop:grover}--\ref{prop:echo} and Toffoli Transfer}\label{app:proofs}

\paragraph{Exact closed-form proof of Proposition~\ref{prop:grover}.}
Write the 3-qubit computational basis as $\ket{b_2 b_1 b_0}$ with $b_0 = q_L$ and target $\ket{000}$. Starting from $\ket{s} = H^{\otimes 3}\ket{000} = \frac{1}{\sqrt{8}}\sum_x \ket{x}$, the implemented oracle and diffuser with $\widetilde{\mathrm{CCZ}}(\phi) = R_{z,L}(\phi)\,\mathrm{CCZ}$ are
\begin{align*}
\widetilde{O}(\phi_o) &= X^{\otimes 3}\, R_{z,L}(\phi_o)\,\mathrm{CCZ}\, X^{\otimes 3} = R_{z,L}(-\phi_o)\, O_0, \\
\widetilde{D}(\phi_d) &= H^{\otimes 3} X^{\otimes 3}\, R_{z,L}(\phi_d)\,\mathrm{CCZ}\, X^{\otimes 3} H^{\otimes 3} = H^{\otimes 3} R_{z,L}(-\phi_d)\, O_0\, H^{\otimes 3},
\end{align*}
where $O_0 = I - 2\ket{000}\bra{000}$ and $R_{z,L}(\phi) = \mathrm{diag}(e^{-i\phi/2}, e^{+i\phi/2})$ on $q_L$ (so $X_L R_{z,L}(\phi) X_L = R_{z,L}(-\phi)$). Evaluating $\alpha_{000}^{(1)}(\phi_o, \phi_d) = \bra{000}\widetilde{D}(\phi_d)\widetilde{O}(\phi_o)\ket{s}$ directly yields
\begin{align*}
\alpha_{000}^{(1)}(\phi_o, \phi_d)
&= -\frac{1}{4\sqrt{2}}\!\left(2 e^{i(\phi_o+\phi_d)/2} + e^{i(\phi_o-\phi_d)/2} + e^{-i(\phi_o-\phi_d)/2} + e^{-i(\phi_o+\phi_d)/2}\right) \\
&= -\frac{1}{4\sqrt{2}}\!\left(4\cos\frac{\phi_o}{2}\cos\frac{\phi_d}{2} + e^{i(\phi_o+\phi_d)/2}\right).
\end{align*}
Taking $|\alpha_{000}^{(1)}(\phi_o,\phi_d)|^2$ gives Eq.~\eqref{eq:F1_twophase} directly, and setting $\phi_o=\phi_d=\phi$ gives Eq.~\eqref{eq:F1_exact}:
\begin{equation*}
F_1(\phi) = \frac{9}{32} + \frac{3}{8}\cos\phi + \frac{1}{8}(2\cos^2\phi - 1) = \frac{1}{4}\!\left(\cos\phi + \frac{3}{4}\right)^2 + \frac{1}{64}.
\end{equation*}
Setting $F_1(\phi) = \frac{1}{8}$ gives $(\cos\phi + \frac{3}{4})^2 = \frac{7}{16}$, whose root on $[-\pi,\pi]$ is $|\phi| = \arccos((-3+\sqrt{7})/4) = 95.0809^\circ$. Setting $p_1(\phi; 16, \varepsilon) = p_1(0; 24, \varepsilon)$ in Eq.~\eqref{eq:ref_model} yields $F_1(\phi_{\mathrm{crit}}) - \frac{1}{8} = \frac{21}{32}(1-\varepsilon)^{\Delta N}$, whose positive-branch root on $[-\pi,\pi]$ is Eq.~\eqref{eq:phi_crit}.

For two iterations ($r=2$, $\phi_o=\phi_d=\phi$), propagating $\widetilde{D}(\phi)\widetilde{O}(\phi)$ a second time yields the exact closed-form target amplitude (verified to $1.45\times 10^{-15}$ against full statevector evolution)
\begin{equation*}
\alpha_{000}^{(2)}(\phi) = \frac{e^{2i\phi} + 2e^{i\phi} + 9 - e^{-2i\phi}}{8\sqrt{2}}.
\end{equation*}
Taking the squared modulus $|\alpha_{000}^{(2)}(\phi)|^2$ collects diagonal squares $(1+4+81+1)/128 = 87/128$ and cross terms directly into Eq.~\eqref{eq:F2_exact} without numerical interpolation:
\begin{align*}
F_2(\phi)
&= \frac{87 + (4+36)\cos\phi + (18-18)\cos(2\phi) - 4\cos(3\phi) - 2\cos(4\phi)}{128} \\
&= \frac{87}{128} + \frac{5}{16}\cos\phi - \frac{1}{32}\cos(3\phi) - \frac{1}{64}\cos(4\phi).
\end{align*}
Finally, equating $p_2(0; 32, \varepsilon^*) = p_1(0; 16, \varepsilon^*)$ gives $(1-\varepsilon^*)^{16} = \frac{21/32}{105/128} = \frac{4}{5}$, establishing Eq.~\eqref{eq:eps_star}.

\paragraph{Proof of Toffoli/QROM transfer curve Eq.~\eqref{eq:qrom_curve}.}
Starting from input state $\ket{000}$, the right-most $H_L H_M$ layer in Eq.~\eqref{eq:qrom_circuit} prepares $\ket{+}_L\ket{+}_M\ket{0}_R = \frac{1}{2}\sum_{b_L,b_M}\ket{b_L, b_M, 0}$. The first corrupted Toffoli $\widetilde{\mathrm{CCX}}(\phi) = H_R R_{z,L}(\phi)\mathrm{CCZ}\, H_R$ maps $\ket{b_L, b_M, 0} \mapsto e^{i\phi(b_L - 1/2)}\ket{b_L, b_M, b_L \wedge b_M}$. Applying $Z_R$ multiplies by $(-1)^{b_L \wedge b_M}$, the second $\widetilde{\mathrm{CCX}}(\phi)$ uncomputes $q_R \to \ket{0}$ while adding another factor $e^{i\phi(b_L - 1/2)}$, and $\mathrm{CZ}_{LM}$ cancels $(-1)^{b_L \wedge b_M}$ identically. Summing over $b_L, b_M$ leaves $\bigl(R_{z,L}(2\phi)\ket{+}_L\bigr)\ket{+}_M\ket{0}_R$; applying the final $H_L H_M$ yields $P(\ket{000}) = |\bra{0}H R_z(2\phi) H\ket{0}|^2 = \cos^2(\phi)$.

\section{Hypothesis Verdict Scorecard}\label{app:sign_audit}

Table~\ref{tab:verdicts} summarizes the diagnostic outcomes across \textbf{H1--H4}, explicitly distinguishing what each test established from what remained outside cloud-access scope.

\begin{table}[t]
\centering
\scriptsize
\caption{Diagnostic hypothesis verdict scorecard across all 86 live Tuna-9 jobs (explicitly scoped to tested mechanisms).}
\label{tab:verdicts}
\begin{tabularx}{\textwidth}{@{}ll>{\raggedright\arraybackslash}p{6.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Hyp. & Mechanism & Key Discriminating Evidence & Scoped Verdict \\
\midrule
\textbf{H1} & Single-qubit coherent $Z$-phase on $q[1]$ & Multi-delay \texttt{wait(3,7)} Ramsey ($\Delta f = -764$ to $-791\,\mathrm{kHz}$); $k=0\text{--}4$ tomography (avg.\ $-112.0^\circ/\mathrm{CCZ}$, increments $-105.6^\circ$ to $-123.1^\circ$); Wave~8 prospective $R_z(+110^\circ)=46.2\%$ vs.\ $R_z(-110^\circ)=6.1\%$; Wave~14 $\ket{111}$ DD $37.6\%$ raw ($41.3\%$ mit.); Wave~15 Toffoli rescue $11.3\%\to 47.9\text{--}54.3\%$; Wave~16 quiet-chain phase sweep minimum at $140^\circ$ and rebound at $180^\circ$. & \textbf{CONFIRMED (Primary)} Persistent rotating-frame detuning on $q[1]$ amplified by un-echoed signed $Z$-dwell (microscopic origin not established from cloud access). \\
\textbf{H2} & Static/pulse $ZZ$ crosstalk & Conditional $ZZ(1,4)$ shift at $k=2$ is $+3.46^\circ$ (vs.\ $-236^\circ$ common-mode); $\ket{+,+,+}$ visibility $V=0.525 \ge 0.504$; single-qubit $R_z(+110^\circ)$ alone rescues $11.7\% \to 46.2\%$. & \textbf{DISFAVORED (Tested scope)} Dominant $ZZ(1,4)$ mechanism ruled out in tested sequence; smaller $ZZ$ terms not excluded. \\
\textbf{H3} & Logical compilation / \texttt{CZ}-order bug & Exact local statevector verification ($<10^{-12}$) and 13/13 QX sampling checks within shot noise; reversed \texttt{CZ}$(4,1)$ unchanged ($13.2\%$ vs.\ $14.3\%$); barriers worsen ($8.7\%$); role-swap $q[1]\leftrightarrow q[6]$ reaches $51.0\%$ on identical logical sequence. & \textbf{DISFAVORED (Tested scope)} Tested logical/argument-order bugs ruled out; hardware lowering unobserved and $\{S,R_z\}/X_{90}$ chirality discrepancy noted. \\
\textbf{H4} & Transient drift / readout bias & Anomaly repeats across 3 time windows over $3\,\mathrm{h}\,48\,\mathrm{min}$ ($12.1\%, 14.3\%, 11.7\%$); Phase~1 nulls stable ($13.65\%$ vs.\ $13.78\%$); $M_{8\times 8}^{-1}$ preserves inversion ($11.0\%$ vs.\ $19.1\%$ \texttt{SWAP}). & \textbf{DISFAVORED (Tested scope)} Readout accounts for $+1.3\,\mathrm{pp}$ null bias only; multi-day drift beyond Dec~8 untested. \\
\bottomrule
\end{tabularx}
\end{table}

\section{Complete 86-Live-Job Provenance Registry}\label{app:provenance}

Table~\ref{tab:provenance} lists every live QuTech Delft Tuna-9 hardware execution analyzed in this study ($86 \times 8{,}192 = 704{,}512$ raw shots, 0\% postselection, \$0.00 cost). Complete verbatim 9-bit histograms and the 13 accompanying QX emulator jobs are archived in \code{06_tuna9_master_86live_jobs_complete.json}.

\begin{table*}[p]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\caption{Complete provenance registry of all 86 live QuTech Tuna-9 jobs ($8{,}192$ shots each; $704{,}512$ total raw shots; $0\%$ postselection; \$0.00 cost) executed on December~8, 2026 across Quantum Inspire Projects~\#881424 (5 baseline jobs) and \#881959 (81 diagnostic/validation jobs; 13 additional QX emulator verification jobs are archived in the master JSON). Asterisk (*) marks original baseline epoch timestamps archived in Project~\#881424; all Project~\#881959 timestamps are verbatim UTC completion times.}
\label{tab:provenance}
\begin{tabular}{@{}rlll@{\hspace{1.2em}}rlll@{}}
\toprule
Job ID & Ph. & Circuit ID & UTC & Job ID & Ph. & Circuit ID & UTC \\
\midrule
1810309 & Orig & \texttt{01\_uniform\_null} & 2026-12-08T06:20Z* & 1812147 & P2 & \texttt{P2\_02\_swap\_ctrl} & 10:07:43Z \\
1810312 & Orig & \texttt{02\_bd13\_g1\_mincz} & 2026-12-08T06:20Z* & 1812164 & P2 & \texttt{P2\_01\_mincz\_ctrl} & 10:08:42Z \\
1810320 & Orig & \texttt{03\_bd13\_g1\_swap\_std} & 2026-12-08T06:20Z* & 1812183 & P2 & \texttt{P2\_09\_noCZ14\_k1\_Y} & 10:09:53Z \\
1810329 & Orig & \texttt{04\_bd13\_g2\_mincz} & 2026-12-08T06:20Z* & 1812190 & P2 & \texttt{P2\_08\_noCZ14\_k1\_X} & 10:21:42Z \\
1810346 & Orig & \texttt{05\_k2of8\_exact100\_mincz} & 2026-12-08T06:20Z* & 1812191 & P2 & \texttt{P2\_07\_2xCZ14\_Y} & 10:21:50Z \\
1811639 & P1 & \texttt{B1\_01\_null\_start} & 09:34:01Z & 1812193 & P2 & \texttt{P2\_06\_2xCZ14\_X} & 10:22:05Z \\
1811647 & P1 & \texttt{B1\_02\_ro\_000} & 09:34:30Z & 1812199 & P2 & \texttt{P2\_10\_pure\_idle\_320ns\_Y} & 10:22:24Z \\
1811660 & P1 & \texttt{B1\_03\_ro\_001} & 09:35:13Z & 1812416 & P3 & \texttt{P3\_01\_chip\_0345\_320ns\_X} & 10:35:01Z \\
1811667 & P1 & \texttt{B1\_04\_ro\_010} & 09:35:42Z & 1812423 & P3 & \texttt{P3\_05\_chip\_127\_640ns\_X} & 10:35:27Z \\
1811673 & P1 & \texttt{B1\_05\_ro\_011} & 09:36:02Z & 1812425 & P3 & \texttt{P3\_04\_chip\_127\_320ns\_Y} & 10:35:34Z \\
1811679 & P1 & \texttt{B2\_01\_ro\_100} & 09:36:23Z & 1812432 & P3 & \texttt{P3\_03\_chip\_127\_320ns\_X} & 10:35:54Z \\
1811706 & P1 & \texttt{B2\_02\_ro\_101} & 09:38:06Z & 1812450 & P3 & \texttt{P3\_02\_chip\_0345\_320ns\_Y} & 10:36:49Z \\
1811712 & P1 & \texttt{B2\_05\_sign\_S\_q1} & 09:38:30Z & 1812483 & P3 & \texttt{P3\_10\_g2\_swap\_q1q6} & 10:38:28Z \\
1811718 & P1 & \texttt{B2\_04\_ro\_111} & 09:38:52Z & 1812492 & P3 & \texttt{P3\_09\_g2\_mincz\_dd\_echo} & 10:39:03Z \\
1811724 & P1 & \texttt{B2\_03\_ro\_110} & 09:39:13Z & 1812521 & P3 & \texttt{P3\_08\_g2\_mincz\_Rz110} & 10:40:35Z \\
1811740 & P1 & \texttt{B6\_05\_groverC\_swap\_q1q6} & 09:40:12Z & 1812536 & P3 & \texttt{P3\_07\_g2\_swap\_48cz} & 10:41:30Z \\
1811741 & P1 & \texttt{B6\_04\_groverB\_cz\_rev} & 09:40:20Z & 1812566 & P3 & \texttt{P3\_06\_g2\_mincz\_ctrl} & 10:43:03Z \\
1811753 & P1 & \texttt{B6\_03\_groverB\_dd\_echo} & 09:42:11Z & 1812593 & P3 & \texttt{P3\_15\_g1\_q1q6\_RzGap25\_rep1} & 10:44:30Z \\
1811754 & P1 & \texttt{B6\_02\_groverA\_swap\_rep} & 09:42:19Z & 1812603 & P3 & \texttt{P3\_15\_g1\_q1q6\_RzGap25\_rep2} & 10:45:10Z \\
1811760 & P1 & \texttt{B6\_01\_groverA\_mincz\_rep} & 09:42:40Z & 1812616 & P3 & \texttt{P3\_14\_chip\_8\_320ns\_Y} & 10:45:49Z \\
1811823 & P1 & \texttt{B3\_05\_tomo\_k2\_Y} & 09:46:43Z & 1812622 & P3 & \texttt{P3\_13\_chip\_8\_320ns\_X} & 10:46:15Z \\
1811829 & P1 & \texttt{B3\_04\_tomo\_k2\_X} & 09:47:24Z & 1812628 & P3 & \texttt{P3\_12\_chip\_6\_320ns\_Y} & 10:46:35Z \\
1811845 & P1 & \texttt{B3\_03\_tomo\_k1\_Y} & 09:47:58Z & 1812634 & P3 & \texttt{P3\_11\_chip\_6\_320ns\_X} & 10:46:58Z \\
1811851 & P1 & \texttt{B3\_02\_tomo\_k1\_X} & 09:48:20Z & 1813241 & P4 & \texttt{P4\_05\_rz\_clock\_and\_sign} & 12:14:18Z \\
1811860 & P1 & \texttt{B3\_01\_tomo\_k0\_X} & 09:49:08Z & 1813243 & P4 & \texttt{P4\_01\_wait3\_12\_X} & 12:14:35Z \\
1811878 & P1 & \texttt{B4\_05\_tomo\_k4\_Y} & 09:50:12Z & 1813250 & P4 & \texttt{P4\_04\_wait7\_12\_Y} & 12:15:02Z \\
1811898 & P1 & \texttt{B4\_04\_tomo\_k4\_X} & 09:51:34Z & 1813273 & P4 & \texttt{P4\_03\_wait7\_12\_X} & 12:17:10Z \\
1811910 & P1 & \texttt{B4\_03\_tomo\_k3\_Y} & 09:52:39Z & 1813284 & P4 & \texttt{P4\_02\_wait3\_12\_Y} & 12:18:01Z \\
1811911 & P1 & \texttt{B4\_02\_tomo\_k3\_X} & 09:52:47Z & 1813311 & P4 & \texttt{P4\_10\_tomo\_swap\_k1\_Y} & 12:20:08Z \\
1811917 & P1 & \texttt{B4\_01\_tomo\_k0\_Y} & 09:53:08Z & 1813323 & P4 & \texttt{P4\_09\_tomo\_swap\_k1\_X} & 12:21:08Z \\
1811929 & P1 & \texttt{B5\_05\_tomo\_k2\_plus3\_X} & 09:54:02Z & 1813329 & P4 & \texttt{P4\_08\_grover\_t111\_q1q6} & 12:21:39Z \\
1811930 & P1 & \texttt{B5\_04\_tomo\_k2\_noCZ14\_Y} & 09:54:09Z & 1813335 & P4 & \texttt{P4\_07\_grover\_t111\_dd} & 12:22:10Z \\
1811936 & P1 & \texttt{B5\_03\_tomo\_k2\_noCZ14\_X} & 09:54:33Z & 1813341 & P4 & \texttt{P4\_06\_grover\_t111\_bare} & 12:22:45Z \\
1811942 & P1 & \texttt{B5\_02\_tomo\_k2\_q4is1\_Y} & 09:54:54Z & 1813368 & P4 & \texttt{P4\_15\_qrom\_chain\_257} & 12:24:54Z \\
1811948 & P1 & \texttt{B5\_01\_tomo\_k2\_q4is1\_X} & 09:55:23Z & 1813385 & P4 & \texttt{P4\_14\_qrom\_role\_q1q6} & 12:26:22Z \\
1811959 & P1 & \texttt{B7\_05\_null\_end} & 09:56:05Z & 1813386 & P4 & \texttt{P4\_13\_qrom\_dd\_echo} & 12:26:31Z \\
1811965 & P1 & \texttt{B7\_04\_tomo\_k2\_plus3\_Y} & 09:56:29Z & 1813387 & P4 & \texttt{P4\_12\_qrom\_swap\_25cz} & 12:26:42Z \\
1811975 & P1 & \texttt{B7\_03\_groverC\_chain\_257} & 09:56:52Z & 1813403 & P4 & \texttt{P4\_11\_qrom\_mincz\_bare} & 12:27:58Z \\
1811976 & P1 & \texttt{B7\_02\_groverB\_barriers} & 09:57:01Z & 1813424 & P4 & \texttt{P4\_20\_sweep257\_deg180} & 12:29:40Z \\
1811988 & P1 & \texttt{B7\_01\_groverA\_g2\_rep} & 09:57:50Z & 1813446 & P4 & \texttt{P4\_19\_sweep257\_deg140} & 12:31:29Z \\
1812128 & P2 & \texttt{P2\_05\_mincz\_dd\_echo} & 10:06:17Z & 1813452 & P4 & \texttt{P4\_18\_sweep257\_deg110} & 12:32:00Z \\
1812139 & P2 & \texttt{P2\_04\_mincz\_Rz\_neg110} & 10:06:54Z & 1813453 & P4 & \texttt{P4\_17\_sweep257\_deg060} & 12:32:07Z \\
1812146 & P2 & \texttt{P2\_03\_mincz\_Rz\_pos110} & 10:07:35Z & 1813454 & P4 & \texttt{P4\_16\_sweep257\_deg000} & 12:32:38Z \\
\bottomrule
\end{tabular}
\end{table*}

\clearpage
\setlength{\bibsep}{3.5pt}
\bibliographystyle{unsrtnat}
\bibliography{references}

@article{Grover1997,
  author  = {Grover, Lov K.},
  title   = {Quantum Mechanics Helps in Searching for a Needle in a Haystack},
  journal = {Physical Review Letters},
  volume  = {79},
  number  = {2},
  pages   = {325--328},
  year    = {1997},
  doi     = {10.1103/PhysRevLett.79.325}
}

@article{Koch2007,
  author  = {Koch, Jens and Yu, Terri M. and Gambetta, Jay and Houck, Andrew A. and Schuster, David I. and Majer, Johannes and Blais, Alexandre and Devoret, Michel H. and Girvin, Steven M. and Schoelkopf, Robert J.},
  title   = {Charge-insensitive qubit design derived from the {Cooper} pair box},
  journal = {Physical Review A},
  volume  = {76},
  number  = {4},
  pages   = {042319},
  year    = {2007},
  doi     = {10.1103/PhysRevA.76.042319}
}

@article{Viola1999,
  author  = {Viola, Lorenza and Knill, Emanuel and Lloyd, Seth},
  title   = {Dynamical Decoupling of Open Quantum Systems},
  journal = {Physical Review Letters},
  volume  = {82},
  number  = {12},
  pages   = {2417--2421},
  year    = {1999},
  doi     = {10.1103/PhysRevLett.82.2417}
}

@article{Khodjasteh2009,
  author  = {Khodjasteh, Kaveh and Viola, Lorenza},
  title   = {Dynamically Error-Corrected Gates for Universal Quantum Computation},
  journal = {Physical Review Letters},
  volume  = {102},
  number  = {8},
  pages   = {080501},
  year    = {2009},
  doi     = {10.1103/PhysRevLett.102.080501}
}

@article{Shende2009,
  author  = {Shende, Vivek V. and Markov, Igor L.},
  title   = {On the {CNOT}-cost of {TOFFOLI} gates},
  journal = {Quantum Information and Computation},
  volume  = {9},
  number  = {5\&6},
  pages   = {461--486},
  year    = {2009},
  doi     = {10.26421/QIC9.5-6-8}
}

@article{Green2013,
  author  = {Green, Todd J. and Sastrawan, Jarrah and Uys, Hermann and Biercuk, Michael J.},
  title   = {Arbitrary quantum control of qubits in the presence of universal noise},
  journal = {New Journal of Physics},
  volume  = {15},
  number  = {9},
  pages   = {095004},
  year    = {2013},
  doi     = {10.1088/1367-2630/15/9/095004}
}

@article{Wallman2016,
  author  = {Wallman, Joel J. and Emerson, Joseph},
  title   = {Noise tailoring for scalable quantum computation via randomized compiling},
  journal = {Physical Review A},
  volume  = {94},
  number  = {5},
  pages   = {052325},
  year    = {2016},
  doi     = {10.1103/PhysRevA.94.052325}
}

@article{Hutchings2017,
  author  = {Hutchings, M. D. and Hertzberg, J. B. and Liu, Y. and Bronn, N. T. and Keefe, G. A. and Brink, Markus and Chow, Jerry M. and Plourde, B. L. T.},
  title   = {Tunable Superconducting Qubits with Flux-Independent Coherence},
  journal = {Physical Review Applied},
  volume  = {8},
  number  = {4},
  pages   = {044003},
  year    = {2017},
  doi     = {10.1103/PhysRevApplied.8.044003}
}

@article{McKay2017,
  author  = {McKay, David C. and Wood, Christopher J. and Sheldon, Sarah and Chow, Jerry M. and Gambetta, Jay M.},
  title   = {Efficient {$Z$} gates for quantum computing},
  journal = {Physical Review A},
  volume  = {96},
  number  = {2},
  pages   = {022330},
  year    = {2017},
  doi     = {10.1103/PhysRevA.96.022330}
}

@article{Pokharel2018,
  author  = {Pokharel, Bibek and Anand, Namit and Fortman, Benjamin and Lidar, Daniel A.},
  title   = {Demonstration of Fidelity Improvement Using Dynamical Decoupling with Superconducting Qubits},
  journal = {Physical Review Letters},
  volume  = {121},
  number  = {22},
  pages   = {220502},
  year    = {2018},
  doi     = {10.1103/PhysRevLett.121.220502}
}

@inproceedings{Murali2019,
  author    = {Murali, Prakash and Baker, Jonathan M. and Javadi-Abhari, Ali and Chong, Frederic T. and Martonosi, Margaret},
  title     = {Noise-Adaptive Compiler Mappings for Noisy Intermediate-Scale Quantum Computers},
  booktitle = {Proceedings of the 24th International Conference on Architectural Support for Programming Languages and Operating Systems (ASPLOS '19)},
  pages     = {1015--1029},
  year      = {2019},
  doi       = {10.1145/3297858.3304075}
}

@inproceedings{Tannu2019,
  author    = {Tannu, Swamit S. and Qureshi, Moinuddin K.},
  title     = {Not All Qubits Are Created Equal: A Case for Variability-Aware Policies for {NISQ}-Era Quantum Computers},
  booktitle = {Proceedings of the 24th International Conference on Architectural Support for Programming Languages and Operating Systems (ASPLOS '19)},
  pages     = {987--999},
  year      = {2019},
  doi       = {10.1145/3297858.3304007}
}

@article{Rol2019,
  author  = {Rol, M. A. and Battistel, F. and Malinowski, F. K. and Bultink, C. C. and Tarasinski, B. M. and Vollmer, R. and Haider, N. and Muthusubramanian, N. and Bruno, A. and Terhal, B. M. and DiCarlo, L.},
  title   = {Fast, High-Fidelity Conditional-Phase Gate Exploiting Leakage Interference in Weakly Anharmonic Superconducting Qubits},
  journal = {Physical Review Letters},
  volume  = {123},
  number  = {12},
  pages   = {120502},
  year    = {2019},
  doi     = {10.1103/PhysRevLett.123.120502}
}

@inproceedings{Murali2020,
  author    = {Murali, Prakash and McKay, David C. and Martonosi, Margaret and Javadi-Abhari, Ali},
  title     = {Software Mitigation of Crosstalk on Noisy Intermediate-Scale Quantum Computers},
  booktitle = {Proceedings of the 25th International Conference on Architectural Support for Programming Languages and Operating Systems (ASPLOS '20)},
  pages     = {1001--1016},
  year      = {2020},
  doi       = {10.1145/3373376.3378477}
}

@inproceedings{Das2021,
  author    = {Das, Poulami and Tannu, Swamit and Dangwal, Siddharth and Qureshi, Moinuddin},
  title     = {{ADAPT}: Mitigating Idling Errors in Qubits via Adaptive Dynamical Decoupling},
  booktitle = {MICRO-54: 54th Annual IEEE/ACM International Symposium on Microarchitecture},
  pages     = {950--962},
  year      = {2021},
  doi       = {10.1145/3466752.3480059}
}

@article{Nation2021,
  author  = {Nation, Paul D. and Kang, Hwajung and Sundaresan, Neereja and Gambetta, Jay M.},
  title   = {Scalable Mitigation of Measurement Errors on Quantum Computers},
  journal = {PRX Quantum},
  volume  = {2},
  number  = {4},
  pages   = {040326},
  year    = {2021},
  doi     = {10.1103/PRXQuantum.2.040326}
}

@article{Negirneac2021,
  author  = {Neg{\^i}rneac, V. and Ali, H. and Muthusubramanian, N. and Battistel, F. and Sagastizabal, R. and Moreira, M. S. and Marques, J. F. and Vlothuizen, W. J. and Beekman, M. and Zachariadis, C. and Haider, N. and Bruno, A. and DiCarlo, L.},
  title   = {High-Fidelity Controlled-{$Z$} Gate with Maximal Intermediate Leakage Operating at the Speed Limit in a Superconducting Quantum Processor},
  journal = {Physical Review Letters},
  volume  = {126},
  number  = {22},
  pages   = {220502},
  year    = {2021},
  doi     = {10.1103/PhysRevLett.126.220502}
}

@article{Proctor2022,
  author  = {Proctor, Timothy and Rudinger, Kenneth and Young, Kevin and Nielsen, Erik and Blume-Kohout, Robin},
  title   = {Measuring the capabilities of quantum computers},
  journal = {Nature Physics},
  volume  = {18},
  pages   = {75--79},
  year    = {2022},
  doi     = {10.1038/s41567-021-01409-7}
}

@inproceedings{Ravi2022,
  author    = {Ravi, Gokul Subramanian and Smith, Kaitlin N. and Gokhale, Pranav and Mari, Andrea and Earnest, Nathan and Javadi-Abhari, Ali and Chong, Frederic T.},
  title     = {{VAQEM}: A Variational Approach to Quantum Error Mitigation},
  booktitle = {2022 IEEE International Symposium on High-Performance Computer Architecture (HPCA)},
  pages     = {288--303},
  year      = {2022},
  doi       = {10.1109/HPCA53966.2022.00029}
}

@article{Niu2022,
  author  = {Niu, Siyuan and Todri-Sanial, Aida},
  title   = {Effects of Dynamical Decoupling and Pulse-Level Optimizations on {IBM} Quantum Computers},
  journal = {IEEE Transactions on Quantum Engineering},
  volume  = {3},
  pages   = {3102510},
  year    = {2022},
  doi     = {10.1109/TQE.2022.3203153}
}

@article{Ezzell2023,
  author  = {Ezzell, Nic and Pokharel, Bibek and Tewala, Lina and Quiroz, Gregory and Lidar, Daniel A.},
  title   = {Dynamical decoupling for superconducting qubits: A performance survey},
  journal = {Physical Review Applied},
  volume  = {20},
  number  = {6},
  pages   = {064027},
  year    = {2023},
  doi     = {10.1103/PhysRevApplied.20.064027}
}

@article{Pokharel2023,
  author  = {Pokharel, Bibek and Lidar, Daniel A.},
  title   = {Better-than-classical {Grover} search via quantum error detection and suppression},
  journal = {npj Quantum Information},
  volume  = {10},
  pages   = {23},
  year    = {2024},
  doi     = {10.1038/s41534-023-00794-6}
}

@inproceedings{Seif2024,
  author    = {Seif, Alireza and Liao, Haoran and Tripathi, Vinay and Krsulich, Kevin and Malekakhlagh, Moein and Amico, Mirko and Jurcevic, Petar and Javadi-Abhari, Ali},
  title     = {Suppressing Correlated Noise in Quantum Computers via Context-Aware Compiling},
  booktitle = {2024 ACM/IEEE 51st Annual International Symposium on Computer Architecture (ISCA)},
  pages     = {310--324},
  year      = {2024},
  doi       = {10.1109/ISCA59077.2024.00031}
}

@article{Coote2025,
  author  = {Coote, Paul and Dimov, Roman and Maity, Smarak and Hartnett, Gavin S. and Biercuk, Michael J. and Baum, Yuval},
  title   = {Resource-Efficient Context-Aware Dynamical Decoupling Embedding for Arbitrary Large-Scale Quantum Algorithms},
  journal = {PRX Quantum},
  volume  = {6},
  number  = {1},
  pages   = {010332},
  year    = {2025},
  doi     = {10.1103/PRXQuantum.6.010332}
}

@article{Tong2025,
  author  = {Tong, Christopher and Zhang, Helena and Pokharel, Bibek},
  title   = {Empirical Learning of Dynamical Decoupling on Quantum Processors},
  journal = {PRX Quantum},
  volume  = {6},
  number  = {3},
  pages   = {030319},
  year    = {2025},
  doi     = {10.1103/h7pq-s159}
}

@article{Vezvaee2025,
  author  = {Vezvaee, Arian and Tripathi, Vinay and Kowsari, Daria and Levenson-Falk, Eli and Lidar, Daniel A.},
  title   = {Virtual-{$Z$} Gates and Symmetric Gate Compilation},
  journal = {PRX Quantum},
  volume  = {6},
  number  = {2},
  pages   = {020348},
  year    = {2025},
  doi     = {10.1103/PRXQuantum.6.020348}
}

@misc{QuTechTuna9Docs,
  author       = {{QuTech Delft / Quantum Inspire}},
  title        = {Tuna Backends: Operational Specifics},
  howpublished = {\url{https://www.quantum-inspire.com/kbase/tuna-operational-specifics/}},
  year         = {2026},
  note         = {Accessed December 8, 2026}
}

@misc{QuTechTuna9Backends,
  author       = {{QuTech Delft / Quantum Inspire}},
  title        = {Transmon Backends ({Tuna-9})},
  howpublished = {\url{https://www.quantum-inspire.com/backends/transmons/}},
  year         = {2026},
  note         = {Accessed December 8, 2026}
}

\end{document}